\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage{url}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Irrationality exponents of reciprocal sums along integer quadratic orbits},
  pdfauthor={Sean Litsey},
  pdfsubject={Diophantine approximation},
  pdfkeywords={irrationality exponent, Hankel determinants, Pade approximation, continued fractions of Laurent series, quadratic orbits}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\LL}{\mathcal L}
\newcommand{\KK}{\mathcal K}
\newcommand{\eps}{\varepsilon}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lift}[1]{#1^{\uparrow}}
\newcommand{\sA}{\mathsf A}
\newcommand{\sB}{\mathsf B}
\newcommand{\kk}{\Bbbk}

\title[Reciprocal sums along integer quadratic orbits]{Irrationality exponents of reciprocal sums\\ along integer quadratic orbits}
\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}
\date{December 18, 2026}

\begin{document}
\begin{abstract}
Let $T(x)=x^2+bx+c$ with $b,c\in\Z$, and let $a$ be an integer whose orbit
under $T$ avoids $0$ and tends to infinity. We study the irrationality
exponent of $S_T(a)=\sum_{n\ge0}1/T^{\circ n}(a)$. The sum is rational only
for $T=x^2-x+1$. For every other $T$ we prove $\mu(S_T(a))=1+\rho(T)$. Here
$\rho(T)$ is the largest limiting ratio of consecutive orders of non-zero
Hankel determinants of the Laurent series $\sum_n1/T^{\circ n}(x)$. It
depends only on $T$ and is rational. The exponent equals $3$ for $x^2-x$
and $x^2+x-1$, $12/5$ for $(x-1)^2$ and $x^2-x-1$, $48/23$ for
$(x-1)(x-3)$ and $68/33$ for $(x-1)(x+2)$. For every other $T$ it is at
most $72/25$, and at most $10752/4609$ when the orbit of $0$ is infinite.
The orbit of $0$ is finite exactly when $c\in\{0,-b-1,-b,-1\}$ or $T=x^2-2$,
and the seven exceptional maps lie there. We prove $\mu=2$ for $x^2+bx$
with $b\ne-1$, for $(x-1)(x+b+1)$ with $b\ge2$, for $x^2\pm1$, and whenever
an odd prime divides $b$ and $c+2$. The rational approximations come from
the continued fraction of the Laurent series. Its functional equation
$F=1/x+F(T)$ turns one good approximation into a better one of about twice
the degree. A symmetry of $T$ shows that every partial quotient of large
degree arises in this way from an approximation of smaller degree.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Sums of reciprocals of rapidly growing integer sequences are a classical
source of explicit irrational numbers. A natural family of such sequences
consists of the orbits of a quadratic polynomial, $t_{n+1}=T(t_n)$. For Sylvester's
sequence $2,3,7,43,\dots$, given by $T(x)=x^2-x+1$, the sum of the
reciprocals telescopes to $1$. For $T(x)=x^2$ one obtains the numbers
$\sum_ns^{-2^n}$. Kmo\v{s}ek~\cite{Kmosek} and Shallit~\cite{Shallit} showed
that their continued fractions have bounded partial quotients. For
$T(x)=x^2-2$ and the starting value $3$ one obtains the sum of the
reciprocals of the Lucas numbers $L_{2^n}$, studied by
Krisman~\cite{KrismanLucas}.

How well such a number $\xi$ can be approximated by rationals is measured
by its irrationality exponent $\mu(\xi)$. This is the supremum of the real
numbers $\mu$ for which $|\xi-p/q|<q^{-\mu}$ has infinitely many solutions
$p/q\in\Q$ with $q\ge1$. Every irrational number has $\mu(\xi)\ge2$. Exact
values of $\mu$ for these sums are known in few cases. Duverney and
Shiokawa~\cite{DuverneyShiokawa} proved $\mu=3$ for the reciprocal sum along
$x^2+x-1$, a recurrence related to Cahen's constant. Krisman proved $\mu=2$
for $T=x^2+bx+c$ whenever some prime divides both $b$ and
$c$~\cite{KrismanOrbits}. In this
paper we express the exponent for every quadratic map with integer
coefficients through an invariant of the map alone. We compute it for six
maps, where it exceeds $2$, and we bound it for all others.

Let $b,c\in\Z$ and $T(x)=x^2+bx+c$. We write $T^{\circ n}$ for the $n$-th
iterate, with $T^{\circ0}(x)=x$. An integer $a$ is \emph{admissible} for
$T$ if $T^{\circ n}(a)\ne0$ for all $n\ge0$ and $|T^{\circ n}(a)|\to\infty$.
For admissible $a$ the terms of
\[
S_T(a)=\sum_{n\ge0}\frac1{T^{\circ n}(a)}
\]
grow doubly exponentially, and the series converges very fast.

Rational approximations to $S_T(a)$ are easy to write down. One sums the
first $k$ terms exactly and replaces the tail by a rational function
evaluated at the integer $T^{\circ k}(a)$. The tail is the value at
$T^{\circ k}(a)$ of the Laurent series
\[
G_T(x)=\sum_{n\ge0}\frac1{T^{\circ n}(x)}=\sum_{k\ge1}g_kx^{-k}\in\Z[[x^{-1}]].
\]
So the natural rational functions to use are the Pad\'e approximants of
$G_T$ at infinity, which are the convergents of its continued fraction. A
convergent of denominator degree $e$ agrees with $G_T$ up to order $e+e'$,
where $e'$ is the degree of the next convergent. When $e'$ is much larger
than $e$, the convergent of degree $e$ is unusually good, and so are the
rational approximations to $S_T(a)$ built from it. The degrees of the
convergents are read off from the \emph{Hankel determinants} of $G_T$,
\[
H_e(T)=\det\bigl(g_{i+j+1}\bigr)_{0\le i,j<e},\qquad H_0(T)=1.
\]
An integer $e$ is the degree of a convergent exactly when $H_e(T)\ne0$
(Lemma~\ref{lem:cf}). A run of vanishing Hankel determinants therefore
means missing convergents, and a partial quotient of large degree. When
$G_T$ is not a rational function, infinitely many $H_e(T)$ are non-zero,
and we define
\[
\rho(T)=\limsup\frac{e'}{e},
\]
the $\limsup$ being taken over pairs $e<e'$ of consecutive integers with
$H_e(T)\ne0$ and $H_{e'}(T)\ne0$. Thus $\rho(T)\ge1$, and $\rho(T)=1$ when
the zero runs of $H_e(T)$ are short compared with $e$. Our first theorem
says that this number determines the exponent.

\begin{theorem}\label{thm:main}
Let $T=x^2+bx+c$ with $b,c\in\Z$, and let $a$ be admissible for $T$.
\begin{enumerate}
\item The sum $S_T(a)$ is rational only for $T=x^2-x+1$. In that case
$S_T(a)=1/(a-1)$.
\item For every other $T$ the number $\rho(T)$ is rational, and
\[
\mu\bigl(S_T(a)\bigr)=1+\rho(T).
\]
The exponent $\mu(S_T(a))$ does not depend on $a$.
\item The exponent takes the following values for six maps:
\[
\begin{array}{c|cccccc}
T&x^2-x&x^2+x-1&(x-1)^2&x^2-x-1&(x-1)(x-3)&(x-1)(x+2)\\\hline
\mu&3&3&12/5&12/5&48/23&68/33
\end{array}
\]
For every other $T$ we have $\mu(S_T(a))\le72/25$.
\end{enumerate}
\end{theorem}

For example $\mu(\tfrac13+\tfrac14+\tfrac19+\tfrac1{64}+\tfrac1{3969}+\cdots)=12/5$
for the map $(x-1)^2$ and $a=3$. The exponent $3$ for $x^2-x$ and
$x^2+x-1$ is due to Duverney and Shiokawa~\cite{DuverneyShiokawa}, and
Theorem~\ref{thm:main} recovers it. The formula $\mu=1+\rho(T)$ is
Theorem~\ref{thm:transfer}, and the six values are computed in
Section~\ref{sec:six}.

The seven special maps share one feature. The forward orbit of the
critical point $0$ is finite. Our second theorem describes the maps with
this property. It also shows that the exponent is uniformly close to $2$
when the orbit of $0$ is infinite.

\begin{theorem}\label{thm:orbit}
Let $T=x^2+bx+c$ with $b,c\in\Z$.
\begin{enumerate}
\item The orbit $\{T^{\circ n}(0):n\ge0\}$ is finite exactly when $c=0$,
$c=-b-1$, $c=-b$, $c=-1$ or $T=x^2-2$.
\item If this orbit is infinite, then $\mu(S_T(a))\le10752/4609$ for every
admissible $a$. Here $10752/4609<7/3$.
\end{enumerate}
\end{theorem}

Indeed $x^2-x$ has $c=0$, the maps $x^2+x-1$ and $x^2-x-1$ have $c=-1$,
the maps $(x-1)^2$, $(x-1)(x-3)$ and $(x-1)(x+2)$ have $c=-b-1$, and
$x^2-x+1$ has $c=-b$. We believe that the exponent is $2$ in all other
cases. The following theorem collects the cases we can prove.

\begin{theorem}\label{thm:two}
We have $\rho(T)=1$, and hence $\mu(S_T(a))=2$ for every admissible $a$, in
each of the following cases.
\begin{enumerate}
\item $T=x^2+bx$ with $b\ne-1$. Here $H_e(T)\ne0$ for every $e$.
\item $T=(x-1)(x+b+1)$ with $b\ge2$ or $b=0$. Here $H_e(T)\ne0$ for every
$e$.
\item Some prime divides $b$ and $c$. This is Krisman's
theorem~\cite[Theorem~1.2]{KrismanOrbits}. It covers every map with $c=-b$
other than $x^2+x-1$ and $x^2-x+1$.
\item Some odd prime divides $b$ and $c+2$. This includes $x^2+1$ and
$x^2-2$.
\end{enumerate}
\end{theorem}

The case $b=0$ of the second item is the map $x^2-1$. Together with
Krisman's results, Theorem~\ref{thm:two} completes the maps without linear
term.

\begin{corollary}\label{cor:allc}
Let $c\in\Z$ and let $a$ be admissible for $T=x^2+c$. Then $S_T(a)$ is
irrational and $\mu(S_T(a))=2$.
\end{corollary}

The cases $c=\pm1$ of Corollary~\ref{cor:allc} were left open by
Krisman~\cite{KrismanOrbits}, who proved the cases $|c|\ge2$ and $c=0$.
Our proof of them rests on two statements about Hankel determinants which
may be of independent interest.

\begin{theorem}\label{thm:minus}
For every $e\ge0$ the number $(-1)^{e(e-1)/2}H_e(x^2-1)$ is the square of
a non-zero integer.
\end{theorem}

\begin{theorem}\label{thm:plus}
For every $e\ge0$ the integers $H_e(x^2-2)$ and $H_{e+1}(x^2-2)$ are
coprime. So for every prime $p$ no two consecutive Hankel
determinants of the reduction of $G_{x^2-2}$ modulo $p$ vanish.
\end{theorem}

Krisman proved that all $H_e(x^2-2)$ are odd~\cite[Lemma~1.5]{KrismanLucas}.
He observed that $|H_e(x^2-2)|$ is a perfect square for $e\le120$ and left
this unproved~\cite[Remark~3.2]{KrismanLucas}. It follows for every $e$
from Corollary~\ref{cor:H2m} below. Conjecture~8.2
of~\cite{KrismanOrbits} states that the reduction of $G_{x^2-2}$ modulo
$3$, which is also the reduction of $G_{x^2+1}$, is badly approximable over
$\F_3$. Theorem~\ref{thm:plus} proves this, and the same statement at every
prime. His Conjecture~8.3 asserts that $G_{x^2\pm1}$ are badly
approximable over $\Q$, together with Corollary~\ref{cor:allc} for
$c=\pm1$. Both parts follow from Theorems~\ref{thm:minus}
and~\ref{thm:plus}.

\begin{conjecture}\label{conj:two}
For every $T$ other than the seven maps of Theorem~\ref{thm:main} we have
$\rho(T)=1$, and hence $\mu(S_T(a))=2$.
\end{conjecture}

The open cases are of three kinds. The first two are the families
$(x-1)(x+b+1)$ with $b=-3$ or $b\le-5$, and $x^2+bx-1$ with $|b|\ge2$. We
show in Theorem~\ref{thm:equiv} that in both families $\rho(T)=1$ holds if
and only if every Hankel determinant is non-zero. The remaining maps of
the finite-orbit classes are covered by Theorem~\ref{thm:two}. The third
kind consists of all $T$ with infinite orbit of $0$. There Hankel
determinants do vanish. For example $H_e(x^2+x+1)=0$ for every
$e=3\cdot2^j$ (Proposition~\ref{prop:c1}), and in the computed range these
are its only zeros. So the conjecture concerns the lengths of zero runs,
not their absence. The numerical evidence is substantial.
Consider the two families of Theorem~\ref{thm:equiv}, without the seven
special maps. Every member with $|b|\le100$ has no Hankel zero up to order
$65536$. Every member with $|b|\le1000$ has none up to order $8192$. For
the $841$ maps with infinite orbit of $0$ and $|b|,|c|\le15$, the largest
relative gap $(e'-e)/e$ between consecutive non-zero orders with
$300\le e<e'\le500$ is $0.0052$. Section~\ref{sec:open} gives the details.

\subsection*{Background}
Van der Poorten and Shallit~\cite{vdPS} explained the continued fractions
of the numbers $\sum_ns^{-2^n}$ by the folding lemma. Their bounded partial
quotients give irrationality exponent $2$. Krisman attributes the
transcendence of the reciprocal sums along quadratic orbits to a theorem of
Becker~\cite{Becker} and its generalization by Duverney, Kurosawa and
Shiokawa~\cite[Section~1.2]{KrismanOrbits}. The latter
authors~\cite{DKS2019} single out the Sylvester map $x^2-x+1$, whose
reciprocal sums are rational, in accordance with
Theorem~\ref{thm:main}. Koizumi~\cite{Koizumi} studied the irrationality
of reciprocal sums of sequences asymptotic to $\alpha^{2^n}$.

Finite irrationality measures for fast converging series of this kind go
back to Duverney~\cite[Theorem~3.2]{Duverney2001}. Duverney and
Shiokawa~\cite{DuverneyShiokawa} studied a family of recurrences related to
Cahen's constant, which contains the map $x^2+x-1$. They obtained $\mu=3$
both for the reciprocal sum along $x^2+x-1$ and for the reciprocal sum of
the same orbit shifted by $1$, which is the sum along $x^2-x$. Duverney,
Kurosawa and Shiokawa~\cite{DKS} computed the irrationality exponent of
fast converging series of rationals under a condition on the denominators.
Krisman observes that this condition fails for $x^2+c$ with
$c\ne0$~\cite[Section~1.2]{KrismanOrbits}.

The approach through Hankel determinants goes back to Coons~\cite{Coons}.
He proved that the sum of the reciprocals of the Fermat numbers has
irrationality exponent $2$, using the link between Hankel determinants and
Pad\'e approximation. Bugeaud, Han, Wen and Yao~\cite{BHWY} turned this
into a general method for Mahler functions at inverse integers. Han's
Hankel continued fractions~\cite{HanHCF} supply the Hankel determinants for
many automatic series. Allouche, Peyri\`ere, Wen and Wen~\cite{APWW}
studied the Hankel determinants of the Thue--Morse sequence.
Badziahin~\cite{Badziahin} showed for a class of Mahler products that the
irrationality exponent at integers equals $2$ exactly when the Laurent
series is badly approximable. Han~\cite{HanStern} proved that the Hankel
determinants of Stern's diatomic sequence do not vanish. He had to work
modulo $4$, because reduction modulo $2$ does not suffice.

Krisman first treated $T=x^2-2$, with an input modulo
$2$~\cite{KrismanLucas}. In~\cite{KrismanOrbits} he proved a criterion, his
Theorem~3.1. If $G_T$ is badly approximable over $\Q$, then $\mu=2$ at
every integer of large modulus. It suffices that the reduction modulo one
prime is badly approximable. If a prime divides $b$ and $c$, then
$T\equiv x^2$ modulo that prime, and this gives his Theorem~1.2. The
nearest precedent for exponents strictly between $2$ and $3$ is Krisman's
study of products~\cite{KrismanProduct}. He proved that $\prod_n(1-1/x_n)$
has exponent $12/5$ along the Sylvester map $x^2-x+1$, and that the
analogous product has exponent $36/17$ along $x^2+x-1$. We have not found
in the literature the exponents $12/5$, $48/23$ and $68/33$ for reciprocal
sums, the formula $\mu=1+\rho(T)$, or the classification of
Theorems~\ref{thm:main} and~\ref{thm:orbit}.

Orthogonal polynomials for measures invariant under a polynomial map were
studied by Barnsley, Geronimo and Harrington~\cite{BGH} and by Bessis and
Moussa~\cite{BessisMoussa}. For such a measure and a quadratic map the
orthogonal polynomials satisfy $P_{2n}=P_n(T)$. We use orthogonal
polynomials of a moment functional that is not positive, and the
Christoffel transformation. We refer to~\cite{Chihara,Zhedanov} for both.

\subsection*{What is needed beyond the existing method}
The method of~\cite{BHWY,KrismanOrbits} gives $\mu=2$ when the Laurent
series is badly approximable, that is, when the partial quotients of its
continued fraction have bounded degree. It gives no exact value when these
degrees are unbounded. This is what happens for the six maps of
Theorem~\ref{thm:main}. An exact exponent then needs two things. First,
one must know all partial quotients of large degree, or equivalently all
long runs of vanishing Hankel determinants. Second, one must bound the
reduced denominators of the resulting rational approximations to $S_T(a)$
from below as well as from above. The upper bounds of
Theorems~\ref{thm:main} and~\ref{thm:orbit} need more. They require that
long runs be excluded for all other $T$ at once.

For the cases with $\mu=2$ a second difficulty appears. The arithmetic
input of~\cite{KrismanOrbits} needs a prime modulo which $T$ becomes $x^2$.
The variant used in Theorem~\ref{thm:two} needs a prime modulo which $T$
becomes $x^2-2$. For $x^2-1$ no such prime exists, and for most maps
neither exists. There one needs a direct handle on the Hankel determinants
over $\Q$.

\subsection*{New ideas}
For a convergent of degree $d$ whose successor has degree $d'$ we call
$\ell=d'-d$ its \emph{gap}. It is the degree of the next partial quotient.
In this language $\rho(T)=\limsup(1+\ell/d)$, and the problem is to find
the long gaps. The proofs rest on the following ideas.
\begin{enumerate}
\item \emph{Lifting approximations through the functional equation.} The
series satisfies $G_T=1/x+G_T(T)$. So if a rational function $R$ is close
to $G_T$, then $\lift R=1/x+R(T)$ is close to $1/x+G_T(T)=G_T$. Since $T$
has degree $2$, the order of contact doubles. If $R$ agrees with $G_T$ up
to order $L$, then $\lift R$ agrees up to order $2L$. The denominator
degree roughly doubles as well. It becomes $2d+1-\delta$, where $d$ is the
degree of $R$ and the defect $\delta\in\{0,1,2\}$ is read from the
behavior of $R$ at $c=T(0)$ (Proposition~\ref{prop:lift}). A gap of length
$1$ or $2$ can only lengthen under lifting when $\delta$ is positive, that
is, when $R$ has a pole at $c$. Under repeated lifting the poles of $R$
travel backwards along the orbit of $0$.
\item \emph{Descent by reflection.} The reflection $x\mapsto-b-x$ exchanges
the two roots of $T(y)=t$. So it fixes $T$, and every function of $T$ is
invariant under it. The series $G_T-1/x=G_T(T)$ is such a function. A
convergent whose gap has length at least $2$ approximates $G_T$ so well
that it inherits this symmetry up to the term $1/x$. It is then the lift of
an approximation of about half its degree
(Proposition~\ref{prop:descent}). Repeating this, every long gap descends
to one of finitely many convergents of small degree. This makes $\rho(T)$
an explicit maximum over finitely many lift sequences, and it shows that
$\rho(T)$ is rational.
\item \emph{Two-sided transference.} Specializing the lifted approximations
at the integers of the orbit of $a$ gives the lower bound
$\mu\ge1+\rho(T)$. The upper bound needs a lower bound for reduced
denominators, since the fractions may reduce. We obtain it by comparison
with the approximation built from the next convergent at the same depth
(Theorem~\ref{thm:transfer}).
\item \emph{Pole accounting on the orbit of $0$.} When the orbit of $0$ is
infinite, a rational function of degree $m$ has a pole at no more than $m$
of its points. So at most $m$ defects of a lift sequence are positive.
When the orbit is finite, the defects are eventually periodic, and three
consecutive maximal defects are impossible outside the seven maps.
Together with closed forms for a few determinants of low order, this gives
the uniform bounds of Theorems~\ref{thm:main} and~\ref{thm:orbit}.
\item \emph{Splitting the moment functional.} Every polynomial can be
written uniquely as $U(T)+xV(T)$. In these coordinates the functional
equation turns the bilinear form with Gram matrix $(g_{i+j+1})$ into a
rank-one perturbation of a tensor product of the same form at half the
size. This gives closed recursions for the Hankel determinants and for the
reproducing kernels at the points of a finite orbit of $0$. We use them
for $x^2+bx$, for $(x-1)(x+b+1)$ with $b\ge2$, and for $x^2-1$.
\item \emph{Bordered Hankel determinants.} For $x^2-2$ the argument has to
work modulo every prime, where orthogonal polynomials may fail to exist.
We therefore border the Hankel matrix by evaluations at the points of the
orbit of $0$. A doubling identity, valid over every field, turns these
determinants into four integer sequences with a stable system of
coprimality relations.
\end{enumerate}

The mechanism behind the classification can be summarized as follows.
Substituting an approximation into $F=1/x+F(T)$ doubles its error order. It
roughly doubles its degree, and it loses one or two degrees when the
approximation has a pole at $T(0)$. A gap of positive relative length
needs such losses again and again. Each loss uses a pole that has
travelled backwards along the orbit of $0$ to the point $c$. When the orbit
of $0$ is infinite, the poles are used up. When it is finite, they can
return, and the seven special maps are exactly those where they return
often enough.

\subsection*{Organization and notation}
Section~\ref{sec:hankel} recalls the link between Hankel determinants and
continued fractions. Section~\ref{sec:lift} proves the lifting and descent
statements, and Section~\ref{sec:transfer} the transference theorem.
Section~\ref{sec:orbit} treats rationality, the orbit of $0$ and the
rationality of $\rho(T)$. Section~\ref{sec:bounds} proves the uniform upper
bounds, and Section~\ref{sec:six} the six exact exponents.
Sections~\ref{sec:split}, \ref{sec:minus} and~\ref{sec:plus} prove that
$\rho(T)=1$ in the cases of Theorem~\ref{thm:two}.
Section~\ref{sec:proofs} assembles the proofs of the theorems above, and
Section~\ref{sec:open} discusses the open cases.

Several proofs use finite exact computations as base cases. They are
reproduced by short Python scripts, available in the folder
\texttt{paper-orbit-sums/anc} of the repository
\url{https://github.com/slitsey/catalan-irrationality-measure}. The script
\texttt{base\_tables.py} reproduces the tables of Section~\ref{sec:six}.
The scripts in the subfolder \texttt{infinite\_orbit} reproduce the
polynomial identities and eliminations of Section~\ref{sec:bounds}. The
scripts \texttt{check\_minus1.py}, \texttt{hankel\_doubling.py} and
\texttt{check\_chebyshev.py} compare the identities of
Sections~\ref{sec:minus} and~\ref{sec:plus} with direct determinants. All
scripts use exact integer or rational arithmetic, and their outputs are
stored next to them.

Throughout, $T=x^2+bx+c$ with $b,c$ in a field $\kk$, usually $\Q$, and
$G=G_T$ with coefficients $g_k$. For a polynomial $P$ in one variable,
$P(T)$ means $P(T(x))$. The order $\ord f$ of a Laurent series
$f\in\kk((x^{-1}))$ is the least $j$ such that $x^{-j}$ occurs in $f$,
with $\ord0=+\infty$. A rational function is strictly proper if it
vanishes at infinity.

\section{Hankel determinants and continued fractions}\label{sec:hankel}

This section collects the facts about Laurent series that the rest of the
paper uses. They are standard, and we include short proofs. We first record
that $G_T$ has integer coefficients and satisfies the functional equation
on which everything else rests. We then recall how the convergents of a
Laurent series are tied to its Hankel determinants. Finally we rewrite the
functional equation as an identity for the linear form attached to $G_T$.
This last form is the one used in the determinant computations of
Sections~\ref{sec:bounds} to~\ref{sec:plus}.

\begin{lemma}\label{lem:coef}
The coefficients $g_k$ of $G_T$ are polynomials in $b$ and $c$ with integer
coefficients, and $G_T(x)=1/x+G_T(T(x))$. The first five coefficients are
\[
g_1=1,\quad g_2=1,\quad g_3=-b,\quad g_4=b^2-c+1,\quad g_5=-b^3+2bc-2b .
\]
\end{lemma}

\begin{proof}
Put $u=1/x$. By induction on $n$ we have $T^{\circ n}(x)=x^{2^n}\Phi_n(u)$
with $\Phi_n\in\Z[b,c][u]$ and $\Phi_n(0)=1$. Indeed
$\Phi_{n+1}=\Phi_n^2+bu^{2^n}\Phi_n+cu^{2^{n+1}}$. Hence $1/T^{\circ n}(x)$ is
$u^{2^n}$ times a power series in $u$ with coefficients in $\Z[b,c]$. The
sum over $n$ converges $u$-adically. The functional equation holds because
$G_T(T(x))=\sum_{n\ge1}1/T^{\circ n}(x)$. The listed coefficients follow by
expanding the terms $n=0,1,2$.
\end{proof}

Let $\kk$ be a field and $f=\sum_{k\ge1}f_kx^{-k}\in x^{-1}\kk[[x^{-1}]]$,
with Hankel determinants $H_e(f)=\det(f_{i+j+1})_{0\le i,j<e}$ and
$H_0(f)=1$. The continued fraction of $f$ is obtained by repeatedly taking
the polynomial part and inverting the remainder. Its partial quotients are
polynomials of degree at least $1$. Let $P_i/Q_i$ be the convergents,
starting with $P_0/Q_0=0/1$, and let $e_i=\deg Q_i$. Then $e_0=0$ and
$e_{i+1}-e_i$ is the degree of the next partial quotient. If $f$ is
rational the expansion stops, and we then put $e_{i+1}=\infty$ after the
last convergent. The following lemma says that the convergents are the
best approximations of their degree, and that they are detected by the
non-vanishing of Hankel determinants.

\begin{lemma}\label{lem:cf}
Let $f$ be as above, with convergents $P_i/Q_i$ of degrees $e_i$.
\begin{enumerate}
\item For every $i$ we have $\ord(Q_if-P_i)=e_{i+1}$, so that
$\ord(f-P_i/Q_i)=e_i+e_{i+1}$.
\item A reduced fraction $P/Q$ with $\deg Q=d$ and $\ord(f-P/Q)>2d$ is a
convergent.
\item For $e\ge0$ we have $H_e(f)\ne0$ if and only if $e$ is one of the
degrees $e_i$.
\item The series $f$ is rational if and only if $H_e(f)=0$ for all large
$e$. If every $\ell$ consecutive integers contain some $e$ with
$H_e(f)\ne0$, then $f$ is not rational and all its partial quotients have
degree at most $\ell$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The matrices $\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)$ of
the partial quotients give $Q_iP_{i-1}-P_iQ_{i-1}=\pm1$. Let $z$ be the
complete quotient of index $i+1$, a Laurent series of degree
$e_{i+1}-e_i$. Then $f=(zP_i+P_{i-1})/(zQ_i+Q_{i-1})$ and
$Q_if-P_i=\pm1/(zQ_i+Q_{i-1})$. The denominator has degree $e_{i+1}$.

(2) Let $i$ be the largest index with $e_i\le d$, so that $e_{i+1}>d$. If
$P/Q\ne P_i/Q_i$, the difference $(PQ_i-P_iQ)/(QQ_i)$ has order at most
$d+e_i$. Both $f-P/Q$ and $f-P_i/Q_i$ have order larger than $d+e_i$, a
contradiction.

(3) The coefficient of $x^{-j-1}$ in $qf$ is $\sum_kq_kf_{k+j+1}$ for
$q=\sum_kq_kx^k$. So $H_e(f)=0$ exactly when some non-zero $q$ of degree
less than $e$ satisfies $\ord(qf-p)\ge e+1$, where $p$ is the polynomial
part of $qf$. If $e_i<e<e_{i+1}$, the pair $(P_i,Q_i)$ is such a pair by
(1). Let $e=e_i\ge1$ and suppose $(p,q)$ is such a pair. The polynomial
$pQ_{i-1}-qP_{i-1}=q(Q_{i-1}f-P_{i-1})-Q_{i-1}(qf-p)$ has positive order,
so it vanishes. As $P_{i-1}$ and $Q_{i-1}$ are coprime, $(p,q)=t\,(P_{i-1},Q_{i-1})$
for a non-zero polynomial $t$. Then $\ord(qf-p)=e_i-\deg t\le e$, a
contradiction.

(4) This follows from (3).
\end{proof}

When $G_T$ is not rational, Lemma~\ref{lem:cf} identifies the integers
$e$ with $H_e(T)\ne0$ with the degrees of the convergents of $G_T$. For a
convergent of degree $d$ with successor degree $d'$ we call $\ell=d'-d$ its
\emph{gap} and $L=d+d'=2d+\ell$ its \emph{error order}. The gap is the
degree of the next partial quotient, and the error order is the order of
$G_T$ minus the convergent, by part~(1). Thus
\[
\rho(T)=\limsup_{d\to\infty}\Bigl(1+\frac{\ell}{d}\Bigr),
\]
where $d$ runs over the convergent degrees of $G_T$. A convergent of degree
$d$ is unique when it exists, by part~(2).

\subsection*{The moment functional}
The Hankel matrix of $G_T$ is the Gram matrix of a bilinear form on
polynomials. Writing the functional equation in terms of this form lets us
compare Hankel matrices of size about $2n$ with those of size $n$. This is
the source of all the determinant identities in this paper.

From now on $G=G_T$. Let $\LL$ be the linear form on $\kk[x]$ defined by
\[
\LL(F)=\text{the coefficient of }x^{-1}\text{ in }F(x)G(x),
\]
so that $\LL(x^k)=g_{k+1}$. We use the same letter for the linear form on
$\kk[y]$ with $\LL(y^k)=g_{k+1}$. The bilinear form
$\langle F_1,F_2\rangle=\LL(F_1F_2)$ has Gram matrix
$(g_{i+j+1})_{0\le i,j<e}$ in the basis $1,x,\dots,x^{e-1}$, and its
determinant is $H_e(T)$.

The polynomials $T^k$ and $xT^k$ are monic of degrees $2k$ and $2k+1$.
Hence every $F\in\kk[x]$ can be written uniquely as $F=U(T)+xV(T)$ with
$U,V\in\kk[y]$. We have $\deg F<2n$ if and only if $\deg U\le n-1$ and
$\deg V\le n-1$, and $\deg F\le2n$ if and only if $\deg U\le n$ and $\deg
V\le n-1$. The functional equation of $G$ takes the following form.

\begin{lemma}\label{lem:split}
For all $U,V\in\kk[y]$,
\begin{equation}\label{eq:split}
\LL\bigl(U(T)+xV(T)\bigr)=U(c)+\LL(V).
\end{equation}
Consequently, for $F_i=U_i(T)+xV_i(T)$,
\begin{equation}\label{eq:gram}
\langle F_1,F_2\rangle=U_1(c)U_2(c)+\LL\bigl(U_1V_2+U_2V_1-bV_1V_2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $F=U(T)+xV(T)$. By Lemma~\ref{lem:coef},
$FG=F/x+U(T)G(T)+xV(T)G(T)$. The coefficient of $x^{-1}$ in $F/x$ is
$F(0)=U(T(0))=U(c)$. For $j\ge0$ the series $T^j$ is a polynomial, and
for $j\le-1$ it has order $-2j\ge2$. So $U(T)G(T)$ has no term in $x^{-1}$. The series $xT^j$ is a polynomial
for $j\ge0$, has order $-2j-1\ge3$ for $j\le-2$, and equals
$x^{-1}+O(x^{-2})$ for $j=-1$. So $xV(T)G(T)$ contributes the coefficient of
$y^{-1}$ in $V(y)G(y)$, which is $\LL(V)$. For~\eqref{eq:gram}, use $x^2=T-c-bx$ to write
\[
F_1F_2=\bigl(U_1U_2+(y-c)V_1V_2\bigr)(T)+x\bigl(U_1V_2+U_2V_1-bV_1V_2\bigr)(T),
\]
and apply~\eqref{eq:split}.
\end{proof}

We shall often need to know whether a convergent has a pole at a given
point, above all at $c=T(0)$. This is decided by a Hankel matrix bordered
by one row of powers of the point. For a point $z\in\kk$ and $N\ge1$ let
$D(N,z)$ be the determinant of the
$N\times N$ matrix whose first $N-1$ rows are $(g_{i+j+1})_{0\le i<N}$ for
$0\le j<N-1$, and whose last row is $(1,z,\dots,z^{N-1})$.

\begin{lemma}\label{lem:border}
Let $d\ge0$ with $H_d(T)\ne0$. The monic polynomial $Q_d$ of degree $d$
with $\LL(x^jQ_d)=0$ for $0\le j<d$ exists, and $D(d+1,z)=H_d(T)\,Q_d(z)$.
If $d$ is a convergent degree, $Q_d$ is the denominator of the convergent
of degree $d$. This convergent has a pole at $z$ if and only if
$D(d+1,z)=0$.
\end{lemma}

\begin{proof}
Expanding along the last row shows that $z\mapsto D(d+1,z)$ is a
polynomial of degree at most $d$ with coefficient $H_d(T)$ in degree $d$.
Replacing the last row by the row $j<d$ gives a matrix with two equal
rows, so $\LL(x^jD(d+1,x))=0$. Uniqueness of $Q_d$ follows from
$H_d(T)\ne0$. For the convergent of degree $d=e_i$ we have
$\ord(Q_iG-P_i)=e_{i+1}\ge d+1$, so $\LL(x^jQ_i)=0$ for $j<d$. Since $P_i$
and $Q_i$ are coprime, the poles are the zeros of $Q_i$.
\end{proof}

\section{Lifting and descent}\label{sec:lift}

This section explains where the long gaps of $G_T$ come from. The
functional equation $G=1/x+G(T)$ gives a way to build new approximations
from old ones. If a rational function $R$ is close to $G$, then
$1/x+R(T)$ is close to $1/x+G(T)=G$. Composition with $T$ doubles orders
at infinity, so the new function is twice as close. We first compute
exactly how its degree and its poles depend on $R$
(Proposition~\ref{prop:lift}). We then prove a converse. A convergent with
a gap of length at least $2$ is always obtained in this way from an
approximation of about half its degree (Proposition~\ref{prop:descent}).
Following this descent to the bottom reduces the study of $\rho(T)$ to
finitely many sequences of lifts (Proposition~\ref{prop:terminal}).

In this section $b,c\in\Z$, we work over $\Q$, and $G=G_T$ is not rational.
For a strictly proper rational function $R$ we write $R=P/Q$ in lowest
terms with $Q$ monic, call $\deg Q$ the degree of $R$, and put
$L(R)=\ord(G-R)$. We define the \emph{lift}
\[
\lift R(x)=\frac1x+R\bigl(T(x)\bigr).
\]
By Lemma~\ref{lem:coef}, $G-\lift R=(G-R)\circ T$, and so
$L(\lift R)=2L(R)$. The lift of $G$ is $G$ itself. At a point
$z\in\overline\Q$, a rational function is either regular, or has a simple
pole with a non-zero residue, or has a pole of order at least $2$. We call
this its local behavior at $z$.

The degree of $\lift R$ is at most $2d+1$, where $d$ is the degree of $R$.
It is smaller when the numerator and the denominator of $\lift R$ share a
factor $x$. This happens exactly when $R$ has a pole at $c=T(0)$, so that
$R(T)$ and $1/x$ both have a pole at $0$. The next proposition measures this loss of degree, which we call the
defect, and records how lifting moves the poles of $R$.

\begin{proposition}\label{prop:lift}
Let $R$ be strictly proper of degree $d$. Define $\delta(R)\in\{0,1,2\}$ by
$\delta(R)=0$ if $R$ is regular at $c$, by $\delta(R)=2$ if $b\ne0$ and $R$
has a simple pole at $c$ with residue $-b$, and by $\delta(R)=1$ otherwise.
\begin{enumerate}
\item The lift $\lift R$ is strictly proper of degree $2d+1-\delta(R)$.
\item Let $z\ne0$. If $R$ is regular at $T(z)$, so is $\lift R$ at $z$. Let
$T'(z)\ne0$ and let $R$ have a pole of order $k$ at $T(z)$. Then $\lift R$
has a pole of order $k$ at $z$. For $k=1$ its residue is that of $R$
divided by $T'(z)$. If $T'(z)=0$ and $R$ has a pole at $T(z)$, then $\lift R$ has a
pole of order at least $2$ at $z$.
\item Suppose $b\ne0$. If $R$ is regular at $c$, then $\lift R$ has a
simple pole at $0$ with residue $1$. If $R$ has a pole of order $k\ge2$ at
$c$, so has $\lift R$ at $0$. If $R$ has a simple pole at $c$ with residue
$r$, then $\lift R$ has a simple pole at $0$ with residue $1+r/b$ when
$r\ne-b$, and is regular at $0$ when $r=-b$. If $b=0$ and $R$ has a pole
at $c$, then $\lift R$ has a pole of order at least $2$ at $0$.
\item Let $L=L(R)$ and $d^\uparrow=2d+1-\delta(R)$. If $2L>2d^\uparrow$, then
$\lift R$ is the convergent of degree $d^\uparrow$, with gap
$2L-2d^\uparrow$. If $2L\le2d^\uparrow$, then $\lift R$ is not a
convergent. If $R$ is a convergent with gap $\ell$, then
$\lift R$ is a convergent if and only if $2\ell-2+2\delta(R)>0$, and this
number is then its gap.
\end{enumerate}
\end{proposition}

\begin{proof}
We have $\lift R=(Q(T)+xP(T))/(xQ(T))$, and $xQ(T)$ is monic of degree
$2d+1$. Let $z\ne0$ be a root of $Q(T)$. Then $P(T(z))\ne0$ because $P$
and $Q$ are coprime, so the numerator equals $zP(T(z))\ne0$ at $z$. Hence
numerator and denominator can only share powers of $x$, and $\delta(R)$ must
be the number of factors $x$ that cancel. The numerator vanishes at $0$
exactly when $Q(c)=0$. This proves~(1) when $R$ is regular at $c$, with
no cancellation.

Near $x=0$ we have $T(x)-c=x(x+b)$. If $R$ has a pole of order $k$ at $c$,
then $R(T(x))$ has a pole of order $k$ at $0$ when $b\ne0$, and of order
$2k$ when $b=0$. If this order is at least $2$, adding $1/x$ does not
change it. The denominator $xQ(T)$ vanishes to order one more, so exactly
one factor $x$ cancels. If $b\ne0$ and $k=1$ with residue $r$, then
$R(T(x))=r/(bx)+O(1)$ and $\lift R=(1+r/b)/x+O(1)$. One factor $x$ cancels
if $r\ne-b$ and two cancel if $r=-b$. This proves~(1) and~(3). Part~(2)
is the local behavior of a composition with a polynomial, since $1/x$ is
regular at $z\ne0$.

For~(4), Lemma~\ref{lem:cf}(2) shows that $\lift R$ is a convergent when
$2L>2d^\uparrow$, and Lemma~\ref{lem:cf}(1) gives its successor degree
$2L-d^\uparrow$. A convergent of degree $d^\uparrow$ has error order larger
than $2d^\uparrow$, which proves the converse. If $R$ is a convergent,
then $L=2d+\ell$ and $2L-2d^\uparrow=2\ell-2+2\delta(R)$.
\end{proof}

By part~(4), a gap of length $1$ or $2$ can only lengthen under lifting
when $R$ has a pole at $c$. We now show that lifting is the only source of
gaps of length at least $2$. The idea is a symmetry. The reflection
$\iota(x)=-b-x$ exchanges the two roots of $T(y)=t$, so $T\circ\iota=T$.
Every function of $T$ is invariant under $\iota$, and in particular so is
$G-1/x=G(T)$. A convergent $R$ with gap at least $2$ agrees with $G$ to such
a high order that $R-1/x$ must be invariant as well. By Galois theory for
the quadratic extension $\Q(x)/\Q(T)$, it is then a function of $T$, and
$R$ is a lift.

\begin{proposition}\label{prop:descent}
Let $R$ be a convergent of degree $d$ with gap $\ell\ge2$ and error order
$L$. Then $L$ is even, and $R=\lift{\widetilde R}$ for a strictly proper rational
function $\widetilde R$ with $L(\widetilde R)=L/2$. Let $m$ be the degree of $\widetilde R$. Then
$d=2m+1-\delta(\widetilde R)$, and the following holds.
\begin{enumerate}
\item If $\ell\ge3$, or if $\ell=2$ and $\delta(\widetilde R)\le1$, then $\widetilde R$ is a
convergent and $m<d$.
\item If $\ell=2$ and $\delta(\widetilde R)=2$, then $m=(d+1)/2$, $L(\widetilde R)=2m$, and $\widetilde R$
is not a convergent.
\end{enumerate}
Every gap of length at least $3$ has even length.
\end{proposition}

\begin{proof}
Let $\iota(x)=-b-x$. Then $T\circ\iota=T$. Put $\Psi=R-1/x$. Since
$G-1/x=G\circ T$ is invariant under $\iota$,
\[
\Psi-\Psi\circ\iota=(R-G)-(R-G)\circ\iota .
\]
The right side has order at least $L$, because $\iota(x)=-x+O(1)$. The
left side is a rational function whose denominator divides
$xQ(x)\,\iota(x)Q(\iota(x))$, of degree $2d+2$. A non-zero rational
function with denominator of degree at most $2d+2$ has order at most
$2d+2$. If $\ell\ge3$, then $L\ge2d+3$ and the difference vanishes. If
$\ell=2$, then $L=2d+2$ is even. Writing $R-G=\alpha x^{-L}+O(x^{-L-1})$, we
get $(R-G)\circ\iota=\alpha x^{-L}+O(x^{-L-1})$, so the difference has
order at least $L+1$ and vanishes again. Thus $\Psi=\Psi\circ\iota$.

The field $\Q(x)$ has degree $2$ over $\Q(T)$, and $\iota$ is the
non-trivial automorphism over $\Q(T)$, since it exchanges the two roots of
$y^2+by+c-T$. So $\Psi=\widetilde R(T)$ for some $\widetilde R\in\Q(y)$. As $\Psi$ vanishes at
infinity, $\widetilde R$ is strictly proper, and $R=\lift{\widetilde R}$. From
$G-R=(G-\widetilde R)\circ T$ we get $L=2L(\widetilde R)$, so $L$ is even. Proposition~\ref{prop:lift}
gives $d=2m+1-\delta(\widetilde R)$.

If $\ell\ge3$, then $L(\widetilde R)=d+\ell/2>d+1\ge2m$, so $\widetilde R$ is a convergent by
Lemma~\ref{lem:cf}(2). If $\ell=2$ and $\delta(\widetilde R)\le1$, then
$L(\widetilde R)=d+1=2m+2-\delta(\widetilde R)>2m$, and again $\widetilde R$ is a convergent. In both cases
$d\ge2m-1$, so $m<d$ when $m\ge2$. If $m=1$ and $d=1$, then $\widetilde R$ and $R$
would both be the convergent of degree $1$, which is impossible since
$L(\widetilde R)=L/2\ne L$. If $m=0$, then $\widetilde R=0$ and $d=1$. This proves~(1). If
$\ell=2$ and $\delta(\widetilde R)=2$, then $d=2m-1$ and $L(\widetilde R)=d+1=2m$. A convergent
of degree $m$ has error order larger than $2m$, which proves~(2).
\end{proof}

Lifting can be repeated as long as the result is a convergent. The
degrees, gaps and error orders along such a sequence then obey a simple
recursion, which we now record. We call the maximal sequence
$R_0,R_1=\lift{R_0},R_2=\lift{R_1},\dots$ of
convergents starting at a convergent $R_0$ the \emph{lift sequence} of $R_0$. We
write $d_k$, $\ell_k$, $L_k$ for the degree, gap and error order of $R_k$,
and $\delta_k=\delta(R_k)$. By Proposition~\ref{prop:lift},
\begin{equation}\label{eq:chainrec}
d_{k+1}=2d_k+1-\delta_k,\qquad \ell_{k+1}=2\ell_k-2+2\delta_k,\qquad L_k=2^kL_0 .
\end{equation}

\begin{lemma}\label{lem:chain}
Consider the lift sequence of a convergent of degree $m=d_0$ with gap $\ell_0$.
\begin{enumerate}
\item For every $k$ in the lift sequence,
$d_k+1=2^k\bigl(m+1-\sum_{i<k}2^{-i-1}\delta_i\bigr)$. Hence
$d_k\ge2^k(m-1)+1$ and $d_k\le2^k(m+1)-1$.
\item If $m\ge2$, then $\ell_k/d_k<(\ell_0+2)/(m-1)$ for every $k$.
\item If the lift sequence is infinite, then $d_k\to\infty$, the limit
$\lambda=\lim_k2^{-k}d_k=m+1-\sum_{i\ge0}2^{-i-1}\delta_i$ is positive, and
$\ell_k/d_k\to L_0/\lambda-2$.
\item If $\ell_0\ge3$, the lift sequence is infinite and $\ell_k-2\ge2^k(\ell_0-2)$.
Hence $\rho(T)\ge1+(\ell_0-2)/(m+1)>1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows from~\eqref{eq:chainrec} by induction, since
$0\le\delta_i\le2$. Part~(2) follows from $\ell_k=2^kL_0-2d_k$ and
$d_k\ge2^k(m-1)+1$, since $L_0-2(m-1)=\ell_0+2$. For~(3), a degree $d_k\ge2$
gives $d_{k+1}\ge2d_k-1>d_k$. A degree $d_k=1$ followed by $d_{k+1}=1$
would make $R_{k+1}=R_k$ by uniqueness, which contradicts
$L_{k+1}=2L_k$. So the degrees eventually exceed $1$ and then increase
strictly. Applying~(1) from a member of degree at least $2$ shows
$\lambda>0$. The limit of $\ell_k/d_k=2^kL_0/d_k-2$ follows. For~(4), the
recursion gives $\ell_{k+1}-2\ge2(\ell_k-2)$. So the gaps stay positive and
the lift sequence is infinite. With~(1), $\ell_k/d_k\ge(2^k(\ell_0-2)+2)/(2^k(m+1))$.
\end{proof}

Part~(2) shows that a lift sequence starting at a convergent of large
degree never has relatively long gaps. Long gaps must therefore come from
lift sequences that start low. To make this precise we follow the descent
of Proposition~\ref{prop:descent} until it stops. A convergent is
\emph{terminal} if its gap is $1$, or if its gap is $2$ and the function
$\widetilde R$ of Proposition~\ref{prop:descent} is not a convergent.

\begin{proposition}\label{prop:terminal}
Let $G=G_T$ be as in this section.
\begin{enumerate}
\item Every convergent of $G$ lies on the lift sequence of a terminal convergent.
\item Let $\bar d\ge3$, and let $v$ be the supremum of the limits
$L_0/\lambda-2$ over the infinite lift sequences of terminal convergents of degree
less than $\bar d$, with $v=0$ if there are none. Then each of these limits is
at most $\rho(T)-1$, and
\[
\rho(T)-1\le\max\Bigl(\frac4{\bar d-1},\,v\Bigr).
\]
\item The number $\rho(T)$ is finite. We have $\rho(T)=1$ if and only if
every gap of $G$ has length at most $2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) A convergent with gap at least $2$ that is not terminal is the lift of
a convergent of smaller degree, by Proposition~\ref{prop:descent}. Repeat
until a terminal convergent is reached. Each step stays within one lift sequence.

(2) The first claim holds because the gaps of a lift sequence are gaps of $G$.
Suppose $\rho(T)-1>\max(4/(\bar d-1),v)$ and choose $\zeta$ strictly between
these numbers. Then infinitely many convergents have $\ell\ge\zeta d$. By
(1) each lies on the lift sequence of a terminal convergent of some degree $m$. If
$m\ge \bar d$, then $m\ge2$ and the gap $\ell_0\le2$ of the terminal convergent
give $\ell/d<4/(m-1)<\zeta$ by Lemma~\ref{lem:chain}(2). So $m<\bar d$. There is
at most one convergent of each degree, so one terminal convergent of degree
less than $\bar d$ carries infinitely many of these convergents on its lift sequence.
Its lift sequence is infinite, and its limit is at least $\zeta>v$. This is a
contradiction.

(3) Take $\bar d=3$ in (2). There are at most three terminal convergents of
degree less than $3$, and each infinite lift sequence has a finite limit. If some
gap has length at least $3$, Lemma~\ref{lem:chain}(4) gives $\rho(T)>1$.
If all gaps have length at most $2$, then $\ell/d\to0$.
\end{proof}

So $\rho(T)$ is governed by the limits of finitely many lift sequences. We
end the section by translating these limits into exponents. For a lift
sequence with infinitely many members the number
\[
1+\Bigl(\frac{L_0}{\lambda}-2\Bigr)=\frac{L_0}{\lambda}-1
\]
is the limit of $d'/d$ along the lift sequence. By Theorem~\ref{thm:transfer}
below, the irrationality exponent is $1+\rho(T)$. So a lift sequence with limit
$L_0/\lambda-1$ contributes the value $L_0/\lambda$ to the exponent. We use
this normalization in Section~\ref{sec:bounds}.

\section{Transference to the orbit sums}\label{sec:transfer}

We now pass from Laurent series to real numbers. The rational
approximations to $S_T(a)$ are those described in the introduction. We sum
the first $k$ terms and evaluate a convergent of $G_T$ at the $k$-th point
of the orbit of $a$. Their sizes follow from the analytic behavior of the
orbit, and they give the lower bound $\mu\ge1+\rho(T)$. The upper bound is
harder, because these fractions may have a large common factor in
numerator and denominator. We bound the reduced denominator from below by
comparing the fraction with the one built from the next convergent at the
same depth $k$.

\begin{theorem}\label{thm:transfer}
Let $T=x^2+bx+c$ with $b,c\in\Z$, and suppose that $G_T$ is not rational.
Then for every admissible integer $a$ the number $S_T(a)$ is irrational
and $\mu(S_T(a))=1+\rho(T)$.
\end{theorem}

\begin{proof}
\emph{Analytic setting.} Let $r_T=2(|b|+|c|)+4$. For $|z|\ge r_T$ we have
$|T(z)|\ge|z|^2-|b||z|-|c|\ge|z|^2/2\ge|z|$. By induction
$|T^{\circ n}(z)|\ge2(|z|/2)^{2^n}$ on this domain. So the series
$\sum_n1/T^{\circ n}(z)$ converges uniformly on $|z|\ge r_T$, including the
point at infinity. Its sum is holomorphic there, and by Cauchy's formula
its Laurent expansion at infinity is $G_T$.

\emph{The tail.} Since $T(x)\to+\infty$ as $|x|\to\infty$, the orbit of $a$
is eventually positive. Removing finitely many terms changes $S_T(a)$ by a
rational number. A rational translation changes reduced denominators by at
most a bounded factor in both directions, so it changes neither
irrationality nor $\mu$. We may therefore assume that $t_0=a$ is large and
positive, and write $t_j=T^{\circ j}(a)$ and $\xi=S_T(a)=G_T(t_0)$. Put
$t_{j+1}=t_j^2e^{\eta_j}$ with $\eta_j=\log(1+b/t_j+c/t_j^2)=O(1/t_j)$.
Then
\[
\log t_j=2^j\log \Theta-\sum_{i\ge j}2^{j-i-1}\eta_i,\qquad
\log \Theta=\log t_0+\sum_{i\ge0}2^{-i-1}\eta_i .
\]
For $t_0$ large we have $\Theta>1$, $\log t_j=2^j\log \Theta+O(1/t_j)$, and hence
$t_j\asymp \Theta^{2^j}$ and $C_k=\prod_{j<k}t_j\asymp \Theta^{2^k-1}$.

\emph{The approximations.} Let $e<e'$ be consecutive convergent degrees,
and let $p_e/q_e$ be the convergent of degree $e$, scaled so that
$p_e,q_e\in\Z[x]$. This is possible since the convergent has rational
coefficients. For $k\ge0$ put
\[
\frac{A_{k,e}}{B_{k,e}}=\sum_{j<k}\frac1{t_j}+\frac{p_e(t_k)}{q_e(t_k)},
\qquad B_{k,e}=C_kq_e(t_k),
\]
so that $A_{k,e},B_{k,e}\in\Z$ and $B_{k,e}\ne0$ for large $k$. Since
$\xi-A_{k,e}/B_{k,e}=G_T(t_k)-p_e(t_k)/q_e(t_k)$, and $G_T-p_e/q_e$ has
order exactly $e+e'$, we get
\begin{equation}\label{eq:sizes}
|B_{k,e}|\asymp \Theta^{2^k(e+1)},\qquad
\Bigl|\xi-\frac{A_{k,e}}{B_{k,e}}\Bigr|\asymp \Theta^{-2^k(e+e')},\qquad
0<|B_{k,e}\xi-A_{k,e}|\ll \Theta^{-2^k(e'-1)}.
\end{equation}
The implied constants depend on $e$, and they are uniform over any finite
set of degrees.

\emph{Irrationality and the lower bound.} Take $e=1$, which is a
convergent degree since $H_1(T)=g_1=1$. Then $e'\ge2$, and the non-zero
numbers $B_{k,1}\xi-A_{k,1}$ tend to $0$. If $\xi$ were $r/s$, these
numbers would have modulus at least $1/s$. So $\xi$ is irrational. For any fixed pair $e<e'$ the fractions $A_{k,e}/B_{k,e}$ are
then infinitely many distinct rationals. Their reduced denominators $q$
satisfy $q\le|B_{k,e}|$, so $|\xi-A_{k,e}/B_{k,e}|\ll q^{-(e+e')/(e+1)}$.
Hence $\mu(\xi)\ge(e+e')/(e+1)$ for every pair, and
$\mu(\xi)\ge\limsup(e+e')/(e+1)=1+\rho(T)$.

\emph{The upper bound.} By Proposition~\ref{prop:terminal}(3), $\rho(T)$ is
finite. Fix a large integer $M$, and consider the finite set of pairs of
consecutive convergent degrees $e<e'$ with $e-1<2M$ and $e'-1\ge M$. Choose
$C\ge1$ such that $|B_{k,e}\xi-A_{k,e}|\le C\Theta^{-2^k(e'-1)}$ for all these
pairs and all $k$. Let $p/q$ be a reduced fraction with $q$ large, and put
$y=\log_{\Theta}(2Cq)$. Choose $k$ with $M\le y/2^k<2M$, and the pair with
$e-1<y/2^k\le e'-1$. This pair lies in the finite set, and
$|B_{k,e}\xi-A_{k,e}|\le1/(2q)$.

If $p/q\ne A_{k,e}/B_{k,e}$, then $|pB_{k,e}-qA_{k,e}|\ge1$ gives
\[
\Bigl|\xi-\frac pq\Bigr|\ge\frac1{q|B_{k,e}|}-\frac{|B_{k,e}\xi-A_{k,e}|}{|B_{k,e}|}
\ge\frac1{2q|B_{k,e}|}\gg q^{-2-2/M}.
\]
For the last step note $2^k(e+1)<y+2\cdot2^k\le y(1+2/M)$.

If $p/q=A_{k,e}/B_{k,e}$, compare $p/q$ with $A_{k,e'}/B_{k,e'}$, built from
the convergent of degree $e'$. Its successor degree $e''$ exceeds $e$, so
by~\eqref{eq:sizes} the two errors have different orders of magnitude for
large $k$, uniformly over the finite set. Hence the two fractions differ,
and $|pB_{k,e'}-qA_{k,e'}|\ge1$. Here $q$ is the reduced denominator. So
\[
1\le q|B_{k,e'}|\Bigl|\frac pq-\frac{A_{k,e'}}{B_{k,e'}}\Bigr|
\ll q\Theta^{2^k(e'+1)}\Theta^{-2^k(e+e')}=q\Theta^{-2^k(e-1)} .
\]
This gives $q\gg \Theta^{2^k(e-1)}$ however much the fraction
$A_{k,e}/B_{k,e}$ reduces. With~\eqref{eq:sizes},
$|\xi-p/q|\gg \Theta^{-2^k(e+e')}\gg q^{-(e+e')/(e-1)}$ for $e\ge2$.

Since $\rho(T)$ is finite, $e'\le(\rho(T)+1)e$ for large $e$, and the least
$e$ in the finite set tends to infinity with $M$. The largest value of
$(e+e')/(e-1)$ over the set is therefore at most $1+\rho(T)+o(1)$ as
$M\to\infty$. Both lower bounds for $|\xi-p/q|$ hold for all large $q$ with
$M$ fixed. Since $1+\rho(T)\ge2$, letting $M\to\infty$ gives
$\mu(\xi)\le1+\rho(T)$.
\end{proof}

\section{Rationality, the orbit of \texorpdfstring{$0$}{0}, and rationality of \texorpdfstring{$\rho$}{rho}}\label{sec:orbit}

By Proposition~\ref{prop:lift}, lengthening a short gap needs a pole at
$c$, and the poles of an approximation move backwards along the orbit of
$0$ under lifting. So the defects of a lift sequence are governed by the
orbit of $0$. This section makes this precise. We first settle when $G_T$
is rational, which is a short application of the lift. We then determine
when the orbit of $0$ is finite. Finally we show that the defects are
eventually periodic, which gives the rationality of $\rho(T)$.
Parts~(1)--(3) of Proposition~\ref{prop:lift} do not use that $G$ is
irrational, and we use them here for any $T$. We write $z_j=T^{\circ
j}(0)$, so that $z_0=0$ and $z_1=c$.

A rational $G$ equals its own lift. Since lifting roughly doubles the
degree, this is possible only in degree $1$, and only with the maximal
defect.

\begin{proposition}\label{prop:rational}
The series $G_T$ is rational if and only if $T=x^2-x+1$. In that case
$G_T=1/(x-1)$, and $S_T(a)=1/(a-1)$ for every admissible $a$.
\end{proposition}

\begin{proof}
Suppose $G=G_T$ is rational of degree $d$. Since $G=\lift G$,
Proposition~\ref{prop:lift}(1) gives $d=2d+1-\delta(G)$, that is
$d=\delta(G)-1\le1$. As $g_1=1$, $d\ge1$. So $d=1$ and $\delta(G)=2$. The
coefficients $g_1=g_2=1$ force $G=1/(x-1)$. By the definition of
$\delta$, the point $1$ is $c$ and the residue $1$ equals $-b$. So $T=x^2-x+1$.
Conversely, for this map $T(x)-1=x(x-1)$ and $T(x)-x=(x-1)^2$, so
\[
\frac1{x-1}-\frac1{T(x)-1}=\frac1x .
\]
Summing this identity along the orbit gives
$\sum_{n<N}1/T^{\circ n}(x)=1/(x-1)-1/(T^{\circ N}(x)-1)$. This proves
$G_T=1/(x-1)$, and $S_T(a)=1/(a-1)$ since $T^{\circ N}(a)\to\infty$.
\end{proof}

The orbit of the critical point $0$ is the path along which poles travel
under lifting. Whether it is finite decides the behavior of the defects,
so we classify the maps for which it is.

\begin{proposition}\label{prop:orbit}
The orbit of $0$ under $T=x^2+bx+c$, with $b,c\in\Z$, is finite exactly in
the following five cases.
\begin{enumerate}
\item $c=0$. Then $0$ is fixed.
\item $c=-b-1\ne0$. Then $0\mapsto c\mapsto0$.
\item $c=-b$. Then $c$ is fixed.
\item $c=-1$. Then $c\mapsto-b\mapsto c$.
\item $T=x^2-2$. Then $0\mapsto-2\mapsto2\mapsto2$.
\end{enumerate}
\end{proposition}

\begin{proof}
The listed cases are checked directly. Let $s=b+c+1$ and assume $c\ne0$.
Writing $z_n=c\nu_n$ we get $\nu_0=0$, $\nu_1=1$, $\nu_2=s$ and
$\nu_{n+1}=c\nu_n^2+b\nu_n+1$, so that
\[
\nu_3=(c+1)s(s-1)+1,\qquad \nu_{n+1}-\nu_n=c\nu_n(\nu_n-1)+(s-2)\nu_n+1 .
\]
The cases $s=0$, $s=1$ and $c=-1$ are the cycles listed above. Otherwise
$c\ge1$ or $c\le-2$, and $s\ge2$ or $s\le-1$. We show that the sequence
$(\nu_n)_{n\ge3}$ is strictly monotone and avoids $\nu_0,\nu_1,\nu_2$, except for
$x^2-2$. Then the orbit is infinite.

If $c\ge1$ and $s\ge2$, then $\nu_3\ge5$ and $\nu_3-s=(c+1)s(s-1)+1-s>0$.
For $\nu_n\ge5$ the difference $\nu_{n+1}-\nu_n$ is positive. If $c\ge1$ and
$s=-S\le-1$, then $\nu_3=(c+1)S(S+1)+1\ge5$, and for $\nu_n\ge \nu_3$ we have
$\nu_{n+1}-\nu_n=\nu_n\bigl(c(\nu_n-1)-S-2\bigr)+1>0$, because
$c(\nu_n-1)\ge2S(S+1)\ge S+3$. If $c=-C\le-2$ and $s\ge2$, then $\nu_3\le-1$,
and for $\nu_n\le-1$ the difference is at most $-2C+1<0$. Finally let
$c=-C\le-2$ and $s=-S\le-1$. Then $\nu_3=-w_3$ with $w_3=(C-1)S(S+1)-1\ge S$.
At $\nu_n=-w$ with $w\ge S$ the difference equals $-w\bigl(C(w+1)-S-2\bigr)+1$.
For $S\ge2$ the bracket is at least $S\ge2$. For $S=1$ and $C\ge3$ we have
$w_3\ge3$ and the bracket is at least $9$. In both cases the sequence
decreases from $\nu_3$ on, and $\nu_3<-S=\nu_2$. The remaining case $C=2$, $S=1$
is $b=0$, $c=-2$, where $\nu_3=\nu_2$.
\end{proof}

The next proposition describes the defects $\delta$ along a sequence of
lifts. For a strictly proper $R$ write $R_i$ for the $i$-fold lift of $R$.
By induction on $i$,
\begin{equation}\label{eq:iterlift}
R_i(x)=\sum_{h<i}\frac1{T^{\circ h}(x)}+R\bigl(T^{\circ i}(x)\bigr).
\end{equation}

\begin{proposition}\label{prop:defects}
Let $R$ be strictly proper of degree $m$, and put $\delta_i=\delta(R_i)$.
\begin{enumerate}
\item If the orbit of $0$ is infinite, then $\delta_i>0$ if and only if $R$
has a pole at $z_{i+1}$. So at most $m$ of the $\delta_i$ are
non-zero.
\item If the orbit of $0$ is finite, then the sequence $(\delta_i)$ is
eventually periodic.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The points $z_j$ are pairwise distinct, and $z_j\ne0$ for $j\ge1$. In
\eqref{eq:iterlift} the term $1/T^{\circ h}(x)$ takes the finite value
$1/z_{h+1}$ at $x=c$. So $R_i$ is regular at $c$ if and only if
$R\circ T^{\circ i}$ is, that is, if and only if $R$ is regular at
$T^{\circ i}(c)=z_{i+1}$.

(2) We follow the local behavior of $R_i$ at the finitely many points of
the orbit, which changes from $i$ to $i+1$ by a fixed rule. Let $Z$ be the
finite orbit of $0$. We encode the local behavior of a
rational function at $z\in Z$ by an element of $\Q\cup\{\infty\}$. The
value $0$ means regular. A non-zero rational $r$ means a simple pole with
residue $r$. The value $\infty$ means a pole of order at least $2$. The residues
are rational because $R_i\in\Q(x)$ and $z\in\Z$. Let $\sigma_z(i)$ be the
code of $R_i$ at $z$. By Proposition~\ref{prop:lift},
$\sigma_z(i+1)=f_z(\sigma_{T(z)}(i))$ for a map $f_z$ of one of two
types. If $T'(z)\ne0$, then $f_z(r)=r/T'(z)+[z=0]$ and $f_z(\infty)=\infty$.
We call such a map affine. If $T'(z)=0$, then $f_z(0)=[z=0]$ and
$f_z(r)=\infty$ for $r\ne0$. Here $[z=0]$ is $1$ if $z=0$ and $0$
otherwise. Moreover $\delta_i$ is a function of $\sigma_c(i)$: it is $0$
for the code $0$, it is $2$ for the code $-b$ when $b\ne0$, and it is $1$
otherwise.

Iterating, $\sigma_c(i)=F_i\bigl(\sigma_{z_{i+1}}(0)\bigr)$ with
$F_i=f_{z_1}\circ f_{z_2}\circ\cdots\circ f_{z_i}$. The sequence $z_j$ is
periodic for $j>j_0$, with some period $p$. Fix $t\in\{0,\dots,p-1\}$ and
let $i=j_0+t+np$. Then $\sigma_{z_{i+1}}(0)$ does not depend on $n$, and
$F_i=A\circ C^{\,n}\circ B_t$, where $A=F_{j_0}$, $B_t$ is a fixed
composition, and $C=f_{z_{j_0+1}}\circ\cdots\circ f_{z_{j_0+p}}$. So
$\sigma_c(i)=A(C^n(w))$ for a fixed $w$. A composition of affine maps is
affine. A composition containing a map of the second type sends every
code except at most one to $\infty$, and sends that code to a fixed value.

If $C$ has the second type, then $C^n(w)$ is constant for $n\ge2$. If $C$
is affine and $w=\infty$, it is constant. Suppose $C$ is affine, $C(r)=\mathsf ar+\mathsf b$ with $\mathsf a\in\Q^\times$, and
$w\ne\infty$. For $\mathsf a=1$ the values $C^n(w)$ form an arithmetic
progression. For $\mathsf a=-1$ they are periodic with period dividing $2$.
Otherwise $C^n(w)=r^*+\mathsf a^n(w-r^*)$ with the fixed point $r^*$, and
the powers $\mathsf a^n$ are pairwise distinct. In every case the sequence
$C^n(w)$ either is periodic or takes each value at most once. Only finitely
many codes are sent by $A$ to $0$ or to $-b$. So $\delta_i$ is eventually
periodic along each residue class $t$, and hence eventually periodic.
\end{proof}

\begin{corollary}\label{cor:rhorational}
If $G_T$ is not rational, then $\rho(T)$ is a rational number.
\end{corollary}

\begin{proof}
For an infinite lift sequence, Lemma~\ref{lem:chain}(3) expresses its limit
through $\lambda=m+1-\sum_i2^{-i-1}\delta_i$. By
Proposition~\ref{prop:defects} the sequence $\delta_i$ is eventually zero
or eventually periodic, so $\lambda$ is rational and so is the limit
$L_0/\lambda-2$. If $\rho(T)>1$, take $\bar d$ with $4/(\bar d-1)<\rho(T)-1$. By
Proposition~\ref{prop:terminal}(2), $\rho(T)-1$ is the largest limit of the
finitely many infinite lift sequences of terminal convergents of degree less than
$\bar d$.
\end{proof}

\section{Uniform upper bounds}\label{sec:bounds}

We now bound $\rho(T)$ for all maps outside the seven exceptional ones. By
Proposition~\ref{prop:terminal}, only infinite lift sequences of terminal convergents
matter, and a lift sequence from a terminal convergent of degree $m$ has limit
$L_0/\lambda-2$ with $L_0\le2m+2$. A large limit needs a small $\lambda$,
that is, many large defects early in the sequence. For large $m$ the
counting of Proposition~\ref{prop:defects} bounds $\lambda$ from below well
enough. For small $m$ it does not, and we use instead explicit
determinants, which show that the small convergents have no pole at $c$.

\subsection{Determinants of low order}
By Lemma~\ref{lem:border}, a convergent of degree $d$ has a pole at $c$
exactly when $D(d+1,c)=0$. For $d\le3$ these bordered determinants, and the
Hankel determinants up to order $5$, have closed forms in $b$ and $c$. We
compute them with the splitting of Lemma~\ref{lem:split}. Put
\[
\Gamma=b(c-1)^2-(b+1)^2,\qquad D_3=D(3,c),\qquad D_4=D(4,c).
\]

\begin{lemma}\label{lem:low}
We have
\begin{gather*}
H_2=-b-1,\qquad H_3=-(c-1)^2,\qquad H_4=H_2\Gamma,\\
D_3=1-bc^2-\bigl(b(b+1)+2\bigr)c,\qquad H_5=D_3^2,\\
D(4,z)=\Gamma\bigl(T(z)-1\bigr)-(c-1)(z+b)\bigl((c-1)T(z)-b-c\bigr).
\end{gather*}
\end{lemma}

\begin{proof}
The identities for $H_2$, $H_3$ and $D_3$ follow by expanding the
determinants with the coefficients of Lemma~\ref{lem:coef}. For the other
three we use the splitting of Lemma~\ref{lem:split}. Write a column
polynomial as $U(T)+xV(T)$ and put $\widehat U=U-bV$. From $x^2=T-c-bx$ one gets
the following rows. The multiplier $xT^j$ gives the row $\LL(y^jW)$. The
multiplier $T^j$ gives $c^jW(c)+\LL(y^jV)+bc^jV(c)$. The evaluation at $z$
gives $\widehat U(T(z))+(z+b)V(T(z))$. The changes of basis are unitriangular.

For $H_4$, the two rows with multipliers $x$ and $xT$ fill the two
$\widehat U$-columns with a Hankel matrix of size $2$, whose determinant is $H_2$.
The rows with multipliers $1$ and $T$, restricted to the $V$-columns, form
the Hankel matrix of size $2$ of the functional $\LL+b\,\mathrm{ev}_c$.
Its determinant is
$(1+b)(bc^2-b)-(1+bc)^2=\Gamma$, and the combined sign is positive.
For $H_5$, subtract $c^j$ times the row of multiplier $1$ from the row of
multiplier $T^j$, for $j=1,2$. The $\widehat U$-block then contains the two rows
$\LL(\widehat U)$, $\LL(yW)$ and the evaluation at $c$, and its determinant is
$D_3$. The $V$-block contains the rows $\LL((y-c)V)$ and
$\LL((y^2-c^2)V)$. Subtracting $c$ times the first from the second and
expanding on the columns $1,y-c,y(y-c)$ gives $D_3$ again, with a positive
combined sign. For $D(4,z)$ take the multipliers $1,x,T-c$ and the
evaluation at $z$. In the Laplace expansion along the two $\widehat U$-columns, the
row of multiplier $x$ takes one slot. The second slot goes to the
evaluation row or to the row of multiplier $1$, and the two products give
the stated formula. The script \texttt{lowdet.py}
verifies all six identities exactly in $\Z[b,c]$, the last one at seven
values of $z$. Since $D(4,z)$ has degree at most $3$ in $z$, this proves
it in $\Z[b,c,z]$.
\end{proof}

\begin{lemma}\label{lem:lowreg}
Let $T$ be none of the seven maps of Theorem~\ref{thm:main}. Then $H_5\ne0$,
every convergent of degree $2$ is regular at $c$, and every convergent of
degree $3$ is regular at $c$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:border}, a convergent of degree $d$ has a pole at $c$
exactly when $D(d+1,c)=0$. We have $D_3=1-c(bc+b^2+b+2)$. So $D_3=0$
forces $c\mid1$. For $c=1$ we get $D_3=-(b+1)^2$, which vanishes only for
$x^2-x+1$. For $c=-1$ we get $D_3=b^2+3\ne0$. So $H_5=D_3^2\ne0$.

Suppose $D_4=0$. Reducing the formula of Lemma~\ref{lem:low} modulo $c$,
with $T(c)=c(b+c+1)$, gives $D_4\equiv b+1$. For $c=0,1,-1$ the value $D_4$
equals $b+1$, $-(b+1)^3$ and $(b-1)(b+1)^2$, and its zeros are listed
maps. Let $|c|=n\ge2$. Then $c\mid b+1$, and we write $b=kc-1$ and
$r=k+1$. Substitution gives
\[
D_4=-c\Bigl(r(c+1)(c-1)^3-k^2c^2(1-rc)\Bigr).
\]
If $r=0$, the bracket equals $-c^2\ne0$. Otherwise $c^2$ divides
$r(c+1)(c-1)^3$, hence divides $r$. Also $r$ is prime to $k$ and to
$1-rc$, so $r$ divides $c^2$. Thus $r=\pm c^2$, $|k|\ge n^2-1$ and
$|1-rc|\ge n^3-1$. Dividing the vanishing bracket by $c^2$ gives
$(n^2-1)^2(n^3-1)\le(n-1)(n+1)^3$, that is $(n-1)(n^3-1)\le n+1$, which is
false for $n\ge2$.
\end{proof}

\subsection{Finite orbit of \texorpdfstring{$0$}{0}}
When the orbit of $0$ is finite, a pole can return to $c$ again and
again, and Proposition~\ref{prop:defects}(1) gives no control. We use
instead the explicit orbits of Proposition~\ref{prop:orbit}. The next lemma
shows that the maximal defect $2$ cannot occur three times in a row,
except for the seven maps. Together with the counting for infinite
orbits, this gives the bound $72/25$.

\begin{lemma}\label{lem:three}
Suppose the orbit of $0$ is finite and $T$ is none of the seven maps. Let
$R$ be strictly proper and $\delta_i=\delta(R_i)$. Then no three
consecutive terms $\delta_i,\delta_{i+1},\delta_{i+2}$ all equal $2$.
Consequently $\sum_{i\ge0}2^{-i-1}\delta_i\le15/8$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:orbit} we have one of the cases $c=0$, $c=-b-1$,
$c=-b$, $c=-1$, $T=x^2-2$. If $b=0$, then $\delta$ never equals $2$. Let
$b\ne0$ and $\delta_i=2$, so that $R_i$ has a simple pole at $c$ with
residue $-b$. By Proposition~\ref{prop:lift}(3), $R_{i+1}$ is regular at $0$.

We show that $\delta_{i+1}\ne2$ or $\delta_{i+2}\ne2$ in each case. If
$c=0$, then $R_{i+1}$ is regular at $c$ and $\delta_{i+1}=0$. If
$c=-b-1\ne0$, then $T(c)=0$, so $R_{i+2}$ is regular at $c$ and
$\delta_{i+2}=0$. If $c=-b$, the point $c$ is fixed with $T'(c)=-b$, so
$R_{i+1}$ has residue $1$ at $c$. Then $\delta_{i+1}=2$ would need $b=-1$,
which gives the map $x^2-x+1$. If $c=-1$, the orbit is
$0\mapsto c\mapsto-b\mapsto c$, and $b\ne\pm1$ since $x^2\pm x-1$ are
excluded. As $T(-b)=c$ and $T'(-b)=-b$, the function $R_{i+1}$ has a
simple pole at $-b$ with residue $1$. As $T(c)=-b$, the behavior of
$R_{i+2}$ at $c$ comes from this pole. If $b=2$, the point $c$ is critical
and $R_{i+2}$ has a pole of order at least $2$ there. Otherwise its residue
is $1/T'(c)=1/(b-2)$. It equals $-b$ only if $(b-1)^2=0$. So
$\delta_{i+2}\ne2$.

For the sum, the first three terms contribute at most
$1+\tfrac12+\tfrac18$, and the remaining terms at most
$\sum_{i\ge3}2^{-i}=\tfrac14$.
\end{proof}

\begin{theorem}\label{thm:4725}
Let $T$ be none of the seven maps of Theorem~\ref{thm:main}. Then
$\rho(T)\le47/25$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:terminal}(2) it suffices to show that every infinite
lift sequence of a terminal convergent has limit at most $22/25$. In terms of the
exponent, $L_0/\lambda\le72/25$. Let the terminal convergent $R_0$ have
degree $m$ and error order $L_0=2m+\ell_0$ with $\ell_0\in\{1,2\}$. By
Lemma~\ref{lem:chain}(3),
$\lambda=m+1-\sum_i2^{-i-1}\delta_i$. Proposition~\ref{prop:defects}(1)
and Lemma~\ref{lem:three} give
\begin{equation}\label{eq:lambdabounds}
\lambda\ge m-1+2^{1-m}\ \text{ (infinite orbit)},\qquad
\lambda\ge m-1+\tfrac18\ \text{ (finite orbit)} .
\end{equation}
For the infinite orbit, at most $m$ defects are positive, each at most
$2$, and the sum is largest when they occur first. We go through the
degrees.

\emph{Degree $0$.} The convergent $0$ has gap $1$ and is regular at $c$,
so its lift sequence ends at once.

\emph{Degree $1$.} Since $g_1=g_2=1$, the convergent of degree $1$ is
$1/(x-1)$. If $b\ne-1$ its gap is $1$, because $H_2=-b-1\ne0$. If moreover
$c\ne1$, it is regular at $c$ and its lift sequence ends at once. If $b=-1$, then
$c\notin\{0,1,-1\}$, so $|c|\ge2$ and the orbit of $0$ is infinite. All
its points are multiples of $c$, so $1$ is not among them. By
Proposition~\ref{prop:defects}(1) all defects vanish, $\lambda=2$, $L_0=4$
and $L_0/\lambda=2$. If $c=1$, then $b\notin\{-1,-2\}$ and the orbit is
infinite. The only pole $1=z_1$ gives $\delta_0=1$ and no other defect. So
$\lambda=3/2$, $L_0=3$ and $L_0/\lambda=2$.

\emph{Degree $2$.} By Lemma~\ref{lem:lowreg} this convergent is regular
at $c$. With gap $1$ its lift sequence ends at once. Gap $2$ needs $H_3=0$, that is
$c=1$. Then its parent is the convergent $1/(x-1)$, so it is not terminal.

\emph{Degree $3$.} By Lemma~\ref{lem:lowreg}, $\delta_0=0$. So
$\lambda\ge4-\sum_{i\ge1}2^{-i}=3$ and $L_0/\lambda\le8/3$.

\emph{Degree $4$.} By Lemma~\ref{lem:lowreg}, $H_5\ne0$, so the gap is
$1$ and $L_0=9$. Both bounds~\eqref{eq:lambdabounds} give
$\lambda\ge25/8$, and $L_0/\lambda\le72/25$.

\emph{Degree $5$.} With gap $1$ we have $L_0=11$ and $\lambda\ge65/16$, so
$L_0/\lambda\le176/65<72/25$. With gap $2$ and terminal, $R_0$ is the lift
of a function $\widetilde R$ of degree $3$ with $\delta(\widetilde R)=2$, by
Proposition~\ref{prop:descent}. For a finite orbit, apply
Lemma~\ref{lem:three} to the sequence $\widetilde R,R_0,R_1,\dots$. Since
$\delta(\widetilde R)=2$, one of $\delta_0,\delta_1$ is at most $1$, and
$\lambda\ge6-(1+\tfrac14+\tfrac12)=\tfrac{17}4$. For an infinite orbit, $\widetilde R$
has a pole at $c=z_1$, and by~\eqref{eq:iterlift} the poles of $R_0$ on
the orbit come from poles of $\widetilde R$ at $z_2,z_3,\dots$. So at most two
defects of the lift sequence are positive, and $\lambda\ge6-\tfrac32=\tfrac92$. With
$L_0=12$ both cases give $L_0/\lambda\le48/17<72/25$.

\emph{Degree at least $6$.} By Lemma~\ref{lem:chain}(2) the limit is at
most $4/5<22/25$.
\end{proof}

\subsection{Infinite orbit of \texorpdfstring{$0$}{0}}\label{sec:infinite}
When the orbit of $0$ is infinite, a convergent of degree $m$ can produce
at most $m$ defects. The bound~\eqref{eq:lambdabounds} alone gives
$L_0/\lambda\le(2m+2)/(m-1+2^{1-m})$, which is weak for small $m$. We
improve it by showing that small convergents have no pole at $c$, or no
pole of residue $-b$ there. Two determinant tests detect such poles. A
pole at $t$ is detected by the bordered determinant $D(m+1,t)$ of
Lemma~\ref{lem:border}. The maximal defect comes from a simple pole at $c$
with residue $-b$. For a good approximation such a pole gives a kernel
vector for the Hankel matrix of the functional $\LL+b\,\mathrm{ev}_c$. Put
\[
J_n=\det\bigl(g_{i+j+1}+bc^{i+j}\bigr)_{0\le i,j<n},
\]
the Hankel determinant of the functional $\LL+b\,\mathrm{ev}_c$. For a
point $t$ let $E_n(t)$ be the determinant of the same matrix with its last
row replaced by $(1,t,\dots,t^{n-1})$.

\begin{lemma}\label{lem:tests}
The following determinant conditions are necessary for the poles in
question.
\begin{enumerate}
\item A convergent of degree $m$ with a pole at $t$ satisfies
$D(m+1,t)=0$.
\item Let $\widetilde R$ be strictly proper of degree $n\ge1$ with $L(\widetilde R)\ge2n$, and
suppose that $\widetilde R$ has a simple pole at $c$ with residue $-b$. Then
$J_n=0$. If $\widetilde R$ also has a pole at a point $t\ne c$, then $E_n(t)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is Lemma~\ref{lem:border}. For~(2) write $\widetilde R=N/((x-c)P)$ in lowest
terms, with $\deg P=n-1$. Write $PG=A+\LL(P)x^{-1}+O(x^{-2})$ with a
polynomial $A$. The polynomial part of $(x-c)PG$ is $(x-c)A+\LL(P)$. Since
$L(\widetilde R)\ge2n$, we have $\ord((x-c)PG-N)\ge n$, so $N$ is this polynomial
part and $N(c)=\LL(P)$. The residue at $c$ is $N(c)/P(c)=-b$, so
$\LL(P)=-bP(c)$. The same inequality says that the coefficients of
$x^{-1},\dots,x^{-(n-1)}$ in $(x-c)PG$ vanish, that is
$\LL(x^{i+1}P)=c\LL(x^iP)$ for $0\le i\le n-2$. Hence
$\LL(x^iP)=c^i\LL(P)=-bc^iP(c)$, and
$(\LL+b\,\mathrm{ev}_c)(x^iP)=0$ for $0\le i<n$. The coefficient vector of
$P$ is a non-zero kernel vector of the matrix of $J_n$, and also of the
matrix of $E_n(t)$ when $P(t)=0$.
\end{proof}

\begin{lemma}\label{lem:lowinf}
Suppose the orbit of $0$ is infinite. Then $D(m+1,c)\ne0$ for $2\le m\le6$.
If moreover $b\ne0$, then $J_3\ne0$ and $J_4\ne0$.
\end{lemma}

\begin{proof}
The orbit is infinite, so $c\notin\{0,-1\}$, $b+c+1\ne0$ and $b\ne-c$, by
Proposition~\ref{prop:orbit}. The cases $m=2,3$ are in
Lemma~\ref{lem:lowreg}. The polynomial identities and congruences used
below are verified in \texttt{check.py} and
\texttt{orthant.py}.

\emph{The case $m=4$.} Put $t=T(c)=c(b+c+1)$ and
$A(y)=(b+1)y^2+(b^2+b+1-c)y+c-1$. Direct expansion gives
\[
-D(5,c)=f:=\Gamma A(t)+(b+c)A(c)\bigl(b+1-(t-1)(c-1)\bigr).
\]
At $c=1$ we get $f=-(b+1)^4(2b+3)$, which has no admissible zero. So
$|c|\ge2$. Suppose $f=0$. Modulo $c$ we have $f\equiv b+1$, so
$b=(r-1)c-1$. Then $f\equiv rc$ modulo $c^2$, so $r=uc$ and
$b=uc^2-c-1$. Then $f\equiv(1+u)c^2$ modulo $c^3$, so $u\equiv-1$ modulo
$c$. For $u=0$ we would have $f=c^2(1+c-c^2)\ne0$. Reducing modulo $u$
gives $f\equiv c^2(1+c-c^2)$. As $u$ is prime to $c$, we get
$uu'=1+c-c^2$ for an integer $u'$, and $u'\equiv-1$ modulo $c$ as well.
Write $u=vc-1$ and $u'=wc-1$. Then $(vw+1)c=v+w+1$.

If $v=0$ or $w=0$, then $u=-1$ or $u=c^2-c-1$. In these cases $f$ is
$c^3$ times a polynomial in $c$ with constant term $5$ or $4$. The
possible roots $c=\pm5$, respectively $c=\pm2,\pm4$, are not roots. Let
$v,w\ne0$. If $vw=-1$, then $v+w+1=1\ne0$, which is impossible. If $v$
and $w$ have the same sign, then $(|v|-1)(|w|-1)\ge0$ gives
$|v+w+1|\le|vw|+2<2|vw+1|$, which contradicts $|c|\ge2$. If they have
opposite signs, write $\{v,w\}=\{-a',d'\}$ with $a',d'\ge1$ and $a'd'\ge2$.
Then $|d'-a'+1|<2(a'd'-1)$ unless $a'=1$, $d'=2$ and $c=-2$. This gives
$b=5$ or $b=-19$, where $f=3888$ and $f=9016920$.

\emph{The case $m=5$.} As a polynomial, $D(6,c)\equiv1$ modulo $c$. So
$D(6,c)=0$ forces $c=\pm1$, hence $c=1$, where
$D(6,c)=2(b+1)^5(b+2)$. Its zeros $b=-1,-2$ give finite orbits.

\emph{The case $m=6$.} Let $f=D(7,c)$. As a polynomial, $f\equiv b+1$
modulo $c$, and at $c=1$ it equals $2(b+1)^6(b+2)$. So a zero has
$|c|\ge2$ and $b=kc-1$. Then $f\equiv(1+k)c$ modulo $c^2$, so $k=uc-1$
and $b=uc^2-c-1$, with $u\ne0$ because $b+c+1\ne0$. Let
$g(u,c)=f(uc^2-c-1,c)$. For each choice of signs $i,j\in\{1,-1\}$ the
polynomial $g\bigl(i(1+X),j(3+Y)\bigr)$ has $176$ coefficients, all non-zero
and of the same sign. So $g$ has no zero with $|u|\ge1$ and $|c|\ge3$. For
$c=\pm2$, the polynomial $g(u,c)$ in $u$ has no integer root.

\emph{The determinant $J_3$.} At $c=1$ it equals $-b(b+1)^3$, which has no
admissible zero with $b\ne0$. So let $|c|\ge2$. Modulo $b$ we have
$J_3\equiv-(c-1)^2$, and modulo $c$ we have $J_3\equiv-(b+1)$. So $b$
divides $(c-1)^2$ and $b=kc-1$. Then $J_3\equiv(2-k)c$ modulo $c^2$, so
$b=wc^2+2c-1$. If $w=0$, then $2c-1$ divides $4(c-1)^2\equiv1$ modulo
$2c-1$, which is impossible for $|c|\ge2$. Let $w\ne0$ and $n=|c|\ge4$.
The integer $q=(c-1)^2/b$ satisfies $qb\equiv-b$ modulo $c^2$, so
$q\equiv-1$ modulo $c^2$, and $|q|\le(n+1)^2/(n^2-2n-1)<n^2-1$. Hence
$q=-1$ and $b=-(c-1)^2$. Then $J_3\equiv-9c^2$ modulo $c^3$, so $c\mid9$,
and $c=\pm9$ are not roots. For $|c|\in\{2,3\}$ the divisibility and the
congruence leave the pairs $(b,c)$ with $b\in\{-16,2\}$ for $c=-3$,
$b\in\{-9,-1,3\}$ for $c=-2$, $b=-1$ for $c=2$, and $b=-4$ for $c=3$.
Only $(-4,3)$ is a zero, and its orbit is finite.

\emph{The determinant $J_4$.} Modulo $b$ we have $J_4\equiv1$, so
$b=\pm1$. For $b=-1$, $J_4$ is $c^2$ times a polynomial in $c$ with
constant term $1$, so $c=\pm1$. For $b=1$, $J_4$ has constant term $8$ as a
polynomial in $c$, and none of $c=1,\pm2,\pm4,\pm8$ is a root. The
remaining values $c\in\{0,\pm1\}$ give finite orbits.
\end{proof}

For degrees $7$ to $11$ single determinants no longer suffice. The cases
that matter need two determinants to vanish at once, and we must show that
they have no common zero with infinite orbit of $0$. These are common zeros
of two polynomials in $\Z[b,c]$, and we compute them by elimination.

\begin{lemma}\label{lem:elim}
For each pair of polynomials in the following table, every common zero
$(b,c)\in\Z^2$ is listed, and all of them have finite orbit of $0$. Here
$z_2=c(b+c+1)$.
\[
\begin{array}{lcl}
\text{polynomials}&\text{degree in }b&\text{common integer zeros }(b,c)\\\hline
D(8,c),\ J_7&217&(1,-1),(-1,0),(-1,1)\\
D(9,c),\ J_8&344&(1,-1),(-1,0),(-1,1),(-1,-1)\\
D(10,c),\ J_9&422&(1,-1),(-1,0),(-1,1)\\
E_5(z_2),\ J_5&135&(-1,0),(-1,1)\\
E_6(z_2),\ J_6&206&(-1,1),(-2,1)
\end{array}
\]
The second column is the degree of the elimination polynomial described in
the proof.
\end{lemma}

\begin{proof}
The polynomials are computed over $\Z[b,c]$ from the coefficients
$g_k\in\Z[b,c]$, by expansion of the determinants along rows. For two
polynomials $f,g$ let $n$ be their larger degree in $c$. The coefficient
matrix of $(f(X)g(Y)-g(X)f(Y))/(X-Y)$, on the monomials $X^iY^j$ with
$i,j<n$ and with $X,Y$ in place of $c$, is the Bezout matrix. At a common
root its kernel contains the vector of powers of $c$, also when leading
coefficients vanish. So its determinant, a polynomial in $b$ of degree at
most $n(\deg_bf+\deg_bg)$, vanishes at every common zero. This polynomial
is computed exactly by evaluating at the integers $0,1,\dots$ up to the
degree bound, by fraction-free elimination, and by Newton interpolation.
It is not identically zero in any of the five cases. Its integer roots are
found as follows. Small roots are removed, and for the remaining factor a
prime $p$ is chosen at which every root modulo $p$ is simple. Each root is
lifted $p$-adically until the modulus exceeds twice the constant term,
after which each residue class contains at most one integer root, which is
tested exactly. For each integer root $b_0$, the integer roots in $c$ of a
non-zero specialization $f(b_0,c)$ or $g(b_0,c)$ are found in the same way,
and both polynomials are tested there. The scripts
\texttt{pairs.py} and \texttt{parent.py} carry this
out with \texttt{eliminate.py}, in integer arithmetic only, and their
outputs are stored with them.
\end{proof}

\begin{theorem}\label{thm:inf}
If the orbit of $0$ is infinite, then $\rho(T)\le6143/4609$.
\end{theorem}

\begin{proof}
Here $T\ne x^2-x+1$, so $G$ is not rational. By
Proposition~\ref{prop:terminal}(2) it suffices to show
$L_0/\lambda\le10752/4609$ for every infinite lift sequence of a terminal
convergent $R_0$ of degree $m$. By Proposition~\ref{prop:lift}(4), the
lift sequence of a convergent with gap $1$ continues only if $\delta_0\ge1$. By
Proposition~\ref{prop:defects}(1) at most $m$ defects are positive.

\emph{Gap $1$.} Then $L_0=2m+1$, and $R_0$ must have a pole at $c$. The
convergent $0$ is regular at $c$, so $m\ge1$. For
$m=1$ this means $c=1$, and the proof of Theorem~\ref{thm:4725} gives
$L_0/\lambda=2$. For $2\le m\le6$ there is no such pole, by
Lemmas~\ref{lem:border} and~\ref{lem:lowinf}. For $7\le m\le9$, the defect
$\delta_0=2$ would need $D(m+1,c)=0$ and, by Lemma~\ref{lem:tests}(2)
applied to $\widetilde R=R_0$, also $J_m=0$. Lemma~\ref{lem:elim} excludes this. So
$\delta_0\le1$, and $\lambda\ge m+1-\tfrac12-(1-2^{1-m})>m-\tfrac12$. This
gives $L_0/\lambda<(2m+1)/(m-\tfrac12)\le30/13$. For $m=10$ we have
$\lambda\ge9+2^{-9}$, so $L_0/\lambda\le21/(9+2^{-9})=10752/4609$. For
$m\ge11$ we have $\lambda>m-1$ and $L_0/\lambda<(2m+1)/(m-1)\le23/10$.

\emph{Gap $2$.} By Proposition~\ref{prop:descent}, $R_0=\lift{\widetilde R}$ where $\widetilde R$
has degree $n=(m+1)/2$, $L(\widetilde R)=2n$ and $\delta(\widetilde R)=2$. So $b\ne0$, and $\widetilde R$ has
a simple pole at $c$ with residue $-b$. By Lemma~\ref{lem:tests}(2),
$J_n=0$. By~\eqref{eq:iterlift}, $R_0$ has a pole at $z_{i+1}$ exactly when
$\widetilde R$ has a pole at $z_{i+2}$. Since $\widetilde R$ already has a pole at $z_1$, at most
$n-1$ defects of the lift sequence of $R_0$ are positive. Now $L_0=2m+2$.

For $n=1$ we have $J_1=1+b=0$. This is the case $m=1$, $b=-1$ of the
proof of Theorem~\ref{thm:4725}, with $L_0/\lambda=2$. For $n=2$ the
convergent of degree $3$ has gap $2$, so $H_4=H_2\Gamma=0$. Either $b=-1$,
or $b\mid(b+1)^2$, which gives $b=1$ and $c=3$. Here $c=-1$ is excluded,
since $x^2+x-1$ has a finite orbit of $0$. For $b=-1$ the convergent of
degree $3$ is the lift of the convergent $1/(x-1)$, which has $\delta=0$.
So it is not terminal, and this case does not occur. For $(b,c)=(1,3)$
Lemma~\ref{lem:low} gives the denominator $D(4,x)/H_3=(x+1)(x^2+x+1)$,
while the orbit of $0$ is positive. So all defects vanish, $\lambda=4$ and
$L_0/\lambda=2$. For $n=3,4$,
Lemma~\ref{lem:lowinf} gives $J_n\ne0$, so these cases do not occur. For
$n=5,6$, a pole of $\widetilde R$ at $z_2$ would give $E_n(z_2)=0$ together with
$J_n=0$, which Lemma~\ref{lem:elim} excludes. So $\delta_0=0$,
$\lambda\ge m+1-\sum_{i\ge1}2^{-i}=m$, and $L_0/\lambda\le(2m+2)/m\le20/9$.
For $n=7$ at most six defects are positive, so
$\lambda\ge14-2(1-2^{-6})=12+\tfrac1{32}$ and
$L_0/\lambda\le28/(12+\tfrac1{32})=896/385$. For $n\ge8$ we have
$\lambda>m-1$ and $L_0/\lambda<(2m+2)/(m-1)\le16/7$.

All these values are at most $10752/4609$.
\end{proof}

\section{The six exceptional exponents}\label{sec:six}

For the six maps of Theorem~\ref{thm:main} we determine all long gaps. The
tool is again Proposition~\ref{prop:terminal}. A finite computation lists the
convergents of small degree whose first lift is a convergent. For each of
them the local behavior on the finite orbit of $0$ evolves by
Proposition~\ref{prop:lift}, and an induction on the residues determines
the whole lift sequence.

\subsection{The maps \texorpdfstring{$x^2-x$}{x\^{}2-x} and \texorpdfstring{$x^2+x-1$}{x\^{}2+x-1}}
For $x^2-x$ the critical point $0$ is fixed, and a single lift sequence
accounts for every convergent. Its defects alternate between $0$ and the
maximal value $2$, which gives the exponent $3$. The map $x^2+x-1$ is
conjugate to $x^2-x$ by a shift, and its reciprocal sums are related by an
explicit identity.

\begin{theorem}\label{thm:three}
We have $\rho(x^2-x)=\rho(x^2+x-1)=2$. Moreover $H_e(x^2-x)\ne0$ exactly
for $e=0$ and $e=d_k=(4\cdot2^k-(-1)^k)/3$, $k\ge0$.
\end{theorem}

\begin{proof}
Let $T=x^2-x$, so $b=-1$, $c=0$, and $0$ is fixed with $T'(0)=-1$. By
Lemma~\ref{lem:coef}, $G=x^{-1}+x^{-2}+x^{-3}+2x^{-4}+O(x^{-5})$. So the
convergent $1/(x-1)$ has error order $4$ and gap $2$, and it is regular
at $c=0$. By Proposition~\ref{prop:lift}, its lift has a simple pole at $0$
with residue $1=-b$, and the next lift is regular at $0$ again. So the
defects alternate $0,2,0,2,\dots$. By~\eqref{eq:chainrec} the degrees are
$d_k=(4\cdot2^k-(-1)^k)/3$ and the error orders are $L_k=4\cdot2^k$. Since
$d_k+d_{k+1}=4\cdot2^k=L_k$, the successor of $d_k$ is $d_{k+1}$. So all
lifts are convergents, and they exhaust the convergent degrees from
$d_0=1$ on. Hence $\rho(T)=\lim d_{k+1}/d_k=2$.

Let $V=x^2+x-1$. Then $T(y)=V(y-1)+1$, so $V^{\circ n}(y-1)=T^{\circ n}(y)-1$.
The identity $1/(y-1)=1/y+1/T(y)$, applied with $T^{\circ n}(y)$ in place
of $y$ and summed over $n$, gives
\[
G_V(y-1)=2G_T(y)-\frac1y .
\]
If $a$ is admissible for $V$, then $a+1$ is admissible for $T$. Indeed
$T^{\circ n}(a+1)=V^{\circ n}(a)+1$, and $V^{\circ n}(a)=-1$ would keep the
orbit of $a$ at the fixed point $-1$. Hence $S_V(a)=2S_T(a+1)-1/(a+1)$, and
$\mu(S_V(a))=\mu(S_T(a+1))=3$ by Theorem~\ref{thm:transfer}. As $G_V$ is
not rational, Theorem~\ref{thm:transfer} applied to $V$ gives $\rho(V)=2$.
\end{proof}

\subsection{Four maps with exponent strictly between \texorpdfstring{$2$}{2} and \texorpdfstring{$3$}{3}}

\begin{theorem}\label{thm:four}
We have
\[
\rho\bigl((x-1)^2\bigr)=\rho(x^2-x-1)=\frac75,\qquad
\rho\bigl((x-1)(x-3)\bigr)=\frac{25}{23},\qquad
\rho\bigl((x-1)(x+2)\bigr)=\frac{35}{33}.
\]
\end{theorem}

For these four maps we argue as for $x^2-x$, but more lift sequences are
involved, and they start at larger degrees. We find them by a finite
computation and then follow each one by tracking residues on the orbit of
$0$. The base cases are the following finite computations. For each map we fix
a bound $\bar d$. Table~\ref{tab:base} lists the degrees below $\bar d$ that are not
convergent degrees, and the convergents of degree below $\bar d$ whose first
lift is a convergent. These are the convergents with gap at least $2$ or
with a pole at $c$. Every other convergent of degree below $\bar d$ has gap $1$
and is regular at $c$. Table~\ref{tab:local} gives the local behavior of
the listed convergents at the points of the orbit of $0$. There a dash
means regular, $s(r)$ means a simple pole with residue $r$, and $p_2$ means
a pole of order at least $2$.

\begin{table}[ht]
\caption{Convergents of degree below $\bar d$ whose first lift is a convergent.
The pairs are $(d,\ell)$, degree and gap.}\label{tab:base}
\[
\begin{array}{llll}
T&\bar d&\text{degrees }e<\bar d\text{ with }H_e=0&\text{listed convergents }(d,\ell)\\\hline
(x-1)^2&12&3,6,11&(1,1),(2,2),(5,2),(8,1),(10,4)\\
x^2-x-1&12&2,4,7,8,9&(1,2),(3,2),(6,4)\\
(x-1)(x-3)&48&6,12,24,47&(5,2),(11,2),(23,2),(46,4)\\
(x-1)(x+2)&68&17,34,67&(8,1),(16,2),(33,2),(66,4)
\end{array}
\]
\end{table}

\begin{table}[ht]
\caption{Local behavior of the listed convergents on the orbit of $0$.}\label{tab:local}
\[
\begin{array}{llll}
T&\text{orbit of }0&d&\text{local behavior}\\\hline
(x-1)^2&(0,1)&1,\ 2,\ 5&(-,s(1)),\ (s(\tfrac12),-),\ (s(1),p_2)\\
&&8,\ 10&(-,s(1)),\ (p_2,p_2)\\
x^2-x-1&(0,-1,1)&1,\ 3&(-,-,s(1)),\ (s(1),s(-\tfrac13),-)\\
&&6&(s(\tfrac43),-,s(-\tfrac13))\\
(x-1)(x-3)&(0,3)&5,\ 11&(-,-),\ (s(1),-)\\
&&23,\ 46&(s(1),s(\tfrac12)),\ (s(\tfrac78),s(\tfrac12))\\
(x-1)(x+2)&(0,-2)&8,\ 16&(-,s(-\tfrac{10}{41})),\ (s(\tfrac{31}{41}),-)\\
&&33,\ 66&(s(1),s(-\tfrac{31}{123})),\ (s(\tfrac{92}{123}),s(-\tfrac13))
\end{array}
\]
\end{table}

The tables are computed from the truncation of $G_T$ at precision
$N=2(\bar d-1)+16$, by the Euclidean algorithm over $\Q$. A convergent of the
truncation of degree $d$ with successor $d'$ and $d+d'\le N$ is a
convergent of $G_T$ with the same successor, by Lemma~\ref{lem:cf}. This
holds for every pair used. The last convergent below $\bar d$ has successor
$14$, $12$, $50$ and $70$ respectively, which is at least $\bar d$. The local
behavior is read from the reduced convergents. The script
\texttt{base\_tables.py} carries out this computation in exact
rational arithmetic and checks both tables.

\begin{proof}[Proof of Theorem~\ref{thm:four}]
We follow each listed convergent along its lift sequence, using
Proposition~\ref{prop:lift}. We write $\varpi_z$ for the residue at $z$.

\emph{The map $(x-1)^2$.} Here $b=-2$, $c=1$, the orbit is $0\mapsto1\mapsto0$,
$T'(0)=-2$, and the point $1$ is critical. The convergent of degree $1$ has
a simple pole at $c$ with residue $1\ne-b$, so $\delta=1$. Its lift has
degree $2$, gap $2$ and behavior $(s(\tfrac12),-)$, so $\delta=0$. The next
lift has degree $5$, gap $2$, error order $12$ and behavior $(s(1),p_2)$.
At the critical point $1$ every pole becomes a pole of order at least $2$,
and such poles persist under lifting. So from degree $5$ on the behavior is
$(p_2,p_2)$ after one more lift, and $\delta=1$ for every lift from degree
$5$ on. The gaps from degree $5$ on are $(5\cdot2^j,2\cdot2^j)$, $j\ge0$,
with limit $2/5$. The convergent of degree $8$ has the same behavior as
that of degree $1$. Its lift sequence has degrees $16$ and $33$, and then the gaps
$(33\cdot2^j,2\cdot2^j)$, with limit $2/33$. The listed convergents of
degrees $2$, $5$ and $10$ lie on the first lift sequence.

\emph{The map $x^2-x-1$.} Here $b=c=-1$, the orbit is
$0\mapsto-1\mapsto1\mapsto-1$, and $T'(0)=-1$, $T'(-1)=-3$, $T'(1)=1$. The
convergent of degree $1$ has gap $2$, error order $4$, and is regular at
$c=-1$. We claim that the lift number $2j$ in its lift sequence is regular at $-1$
and has a simple pole at $1$ with residue $(-\tfrac13)^j$. This holds for
$j=0$. Given it at lift $2j$, we have $\delta=0$, and the next lift has
residue $(-\tfrac13)^{j+1}$ at $-1$ and is regular at $1$. This residue is
not $-b=1$, so $\delta=1$, and the following lift has residue
$(-\tfrac13)^{j+1}$ at $1$ and is regular at $-1$. So the defects
alternate $0,1,0,1,\dots$. By~\eqref{eq:chainrec} the degrees are
$(5\cdot4^j-2)/3$ and $(10\cdot4^j-1)/3$, with error orders $4\cdot2^k$.
The gaps are
\[
\Bigl(\frac{5\cdot4^j-2}3,\frac{2\cdot4^j+4}3\Bigr),\qquad
\Bigl(\frac{10\cdot4^j-1}3,\frac{4\cdot4^j+2}3\Bigr)\qquad(j\ge0).
\]
They are positive, and their relative lengths tend to $2/5$. The
convergents of degrees $3$ and $6$ lie on this lift sequence.

\emph{The map $(x-1)(x-3)$.} Here $b=-4$, $c=3$, the orbit is
$0\mapsto3\mapsto0$, $T'(0)=-4$ and $T'(3)=2$. The convergent of degree $5$
is regular on the orbit, so the first two lifts have $\delta=0$, degrees
$11$ and $23$, and gap $2$. At degree $23$ the residues are
$(\varpi_0,\varpi_3)=(1,\tfrac12)$ and the error order is $48$. A lift
maps the residues to $(1-\varpi_3/4,\varpi_0/2)$. The region
$0<\varpi_0\le1$, $0<\varpi_3\le\tfrac12$ is mapped into itself, and
$\varpi_3\ne4=-b$ there. So $\delta=1$ from degree $23$ on, and the gaps
are $(23\cdot2^j,2\cdot2^j)$, with limit $2/23$. The other listed
convergents lie on this lift sequence.

\emph{The map $(x-1)(x+2)$.} Here $b=1$, $c=-2$, the orbit is
$0\mapsto-2\mapsto0$, $T'(0)=1$ and $T'(-2)=-3$. The convergent of degree
$8$ has a simple pole at $c$ with residue $-\tfrac{10}{41}\ne-1$, so
$\delta=1$. Its lifts have degrees $16$ and $33$ and gaps $2$. At degree
$33$ the residues are $(\varpi_0,\varpi_{-2})=(1,-\tfrac{31}{123})$ and the
error order is $68$. A lift maps the residues to
$(1+\varpi_{-2},-\varpi_0/3)$. The region $0<\varpi_0\le1$,
$-\tfrac13\le\varpi_{-2}<0$ is mapped into itself, and $\varpi_{-2}\ne-1$
there. So $\delta=1$ from degree $33$ on, and the gaps are
$(33\cdot2^j,2\cdot2^j)$, with limit $2/33$. The other listed convergents
lie on this lift sequence.

\emph{Conclusion.} In each case the lift sequences above are infinite. Their
largest limit $v$ equals $2/5$, $2/5$, $2/23$ and $2/33$ respectively. A
terminal convergent of degree less than $\bar d$ with an infinite lift sequence has a
first lift that is a convergent, so it is one of the listed convergents.
We have $4/(\bar d-1)<v$ in each case, since $4/11<2/5$, $4/47<2/23$ and
$4/67<2/33$. By Proposition~\ref{prop:terminal}(2), $\rho(T)-1=v$.
\end{proof}

\section{Splitting the moment functional}\label{sec:split}

We now turn to the maps with $\rho(T)=1$. By
Proposition~\ref{prop:terminal}(3) it suffices to bound the gaps by $2$. For
the maps of this section we prove more, namely that every Hankel
determinant is non-zero. The tool is Lemma~\ref{lem:split}. In the basis
$T^k,xT^k$ the Gram matrix of $\LL$ in degree about $2n$ is built from the
Gram matrix in degree $n$ and an evaluation at $c$. Hankel determinants of
order $2n$ and $2n+1$ are therefore expressed through data of order $n$,
and non-vanishing can be proved by induction on $n$. The data needed are
values of reproducing kernels at the points of the orbit of $0$. When this
orbit is short, the induction closes on finitely many quantities. In this
section $\kk$ is any field and $b,c\in\kk$.

\subsection{The fixed critical point}
The simplest case is a fixed critical point. Then the evaluation at $c=0$
that appears in the splitting can be absorbed into the functional, and a
one-parameter family of Hankel determinants satisfies a closed recursion.
Let $c=0$, so that $T=x^2+bx$ and $T(0)=0$. For $s\in\kk$ let $\widetilde H_n(s)$ be
the Hankel determinant of order $n$ of the functional
$\LL+s\,\mathrm{ev}_0$, that is $\det(g_{i+j+1}+s[i=j=0])_{0\le i,j<n}$.
So $\widetilde H_n(0)=H_n(T)$, $\widetilde H_0(s)=1$ and $\widetilde H_1(s)=1+s$. We also use $D(n,0)$, the determinant with the $n-1$ rows
$\LL(x^j\cdot)$, $j\le n-2$, and the last row of evaluation at $0$.
So $D(1,0)=1$.

\begin{proposition}\label{prop:fixedrec}
For $m\ge1$ and $s\in\kk$, up to signs,
\[
\begin{gathered}
\widetilde H_{2m}(s)=\pm \widetilde H_m(0)\,\widetilde H_m\bigl(b(1+s)\bigr),\qquad
\widetilde H_{2m+1}(s)=\pm(1+s)\,D(m+1,0)^2,\\
D(2m,0)=\pm D(m,0)\,\widetilde H_m(0),\qquad
D(2m+1,0)=\pm D(m+1,0)\,\widetilde H_m(0).
\end{gathered}
\]
\end{proposition}

\begin{proof}
Let $\LL_s=\LL+s\,\mathrm{ev}_0$. Take as columns the polynomials
$A=U(T)+xV(T)$ of the relevant degree, with coordinates $(\widehat U,V)$ where
$\widehat U=U-bV$, and take as rows the functionals $A\mapsto\LL_s(MA)$ for the
monic multipliers $M\in\{T^j,xT^j\}$. All these changes of basis are
unitriangular. For $B=U_1(T)+xV_1(T)$, Lemma~\ref{lem:split} with $c=0$ and
$x^2=T-bx$ gives
\[
\LL_s(BA)=(1+s)U_1(0)U(0)+\LL\bigl(U_1V+V_1\widehat U\bigr).
\]
So the multiplier $xT^j$ gives the row $\LL(y^jW)$, which involves only
$\widehat U$. The multiplier $T^j$ with $j\ge1$ gives the row $\LL(y^jV)$, which
involves only $V$. The multiplier $1$ gives
$(1+s)\widehat U(0)+\LL(V)+b(1+s)V(0)$.

Order $2m$: both $\widehat U$ and $V$ range over polynomials of degree less than
$m$. The $m$ rows of multipliers $xT^j$ form the block $(\widetilde H_m(0)\mid0)$. The
$m$ rows of multipliers $T^j$, restricted to the $V$-columns, form the
Hankel matrix of $\LL+b(1+s)\mathrm{ev}_0$. The matrix is block triangular,
which gives the first formula.

Order $2m+1$: now $\widehat U$ has degree at most $m$ and $V$ degree less than $m$.
The $m$ rows of multipliers $T^j$ with $1\le j\le m$ involve only the
$V$-columns, with the matrix $(g_{j+k+1})_{1\le j\le m,0\le k<m}$. Expanding
$D(m+1,0)$ along its evaluation row $(1,0,\dots,0)$ shows that this
matrix has determinant $\pm D(m+1,0)$. By Laplace expansion along these
$m$ rows, the complementary minor consists of the $m$ rows of multipliers
$xT^j$ and the row of multiplier $1$, restricted to the $\widehat U$-columns. The
latter restricts to $(1+s)$ times evaluation at $0$, so this minor equals
$(1+s)D(m+1,0)$.

For $D(2m,0)$ and $D(2m+1,0)$ take $s=0$ and subtract the
evaluation row, which is $\widehat U(0)+bV(0)$, from the row of multiplier $1$.
This row becomes $\LL(V)$. The rows of multipliers $T^j$, $0\le j\le m-1$,
then involve only the $V$-columns and form the matrix of $\widetilde H_m(0)$. The
complementary minor consists of the rows of multipliers $xT^j$ and the
evaluation row on the $\widehat U$-columns, where the evaluation row restricts to
evaluation at $0$. It is $D(m,0)$ for order $2m$ and $D(m+1,0)$ for order
$2m+1$.
\end{proof}

\begin{theorem}\label{thm:fixed}
Let $\kk=\Q$ and $b\in\Z\setminus\{-1\}$, or let $\kk$ be any field and
$b=0$. Then $H_n(x^2+bx)\ne0$ for every $n\ge0$.
\end{theorem}

\begin{proof}
Choose a set $I\subseteq\kk$ with $0\in I$, $-1\notin I$ and
$b(1+s)\in I$ for $s\in I$. For $|b|\ge2$ take $I=b\Z$, for
$b=1$ the non-negative integers, and for $b=0$ the set $\{0\}$. We prove
by induction on $n$ that $\widetilde H_n(s)\ne0$ for all $s\in I$ and that
$D(n,0)\ne0$. For $n\le1$ this holds, since $1+s\ne0$. For $n\ge2$
write $n=2m$ or $n=2m+1$ with $m\ge1$. All indices on the right sides of
Proposition~\ref{prop:fixedrec} are smaller than $n$, and the arguments of
$\widetilde H_m$ lie in $I$.
\end{proof}

For $b=-1$ the induction fails at once, as it must: $H_2(x^2-x)=0$. The
case $b=0$ over $\F_p$ is the reduction of $\sum_nx^{-2^n}$, the series of
the power map.

\subsection{The kernel recursion}
For a general $c$ the evaluation at $c$ cannot be absorbed, and the
splitting gives a rank-one perturbation of a tensor product. The
determinant of such a matrix, and its inverse, are given by the classical
formulas for rank-one updates. They involve the reproducing kernel of
order $n$ at the point $c$. We first recall the kernel.

Let $B_n=(g_{i+j+1})_{0\le i,j<n}$ and $\pi_n(z)=(1,z,\dots,z^{n-1})^{t}$.
When $H_n\ne0$ put $\KK_n(z,w)=\pi_n(z)^tB_n^{-1}\pi_n(w)$, and put $\KK_0=0$.
Then $\LL(\KK_n(\cdot,w)P)=P(w)$ for every polynomial $P$ of degree less
than $n$. When $H_n\ne0$ the monic orthogonal polynomial $Q_n$ of degree
$n$ exists. If also $H_{n+1}\ne0$, then $h_n=\LL(Q_n^2)=H_{n+1}/H_n$ and
\begin{equation}\label{eq:CD}
\KK_{n+1}(z,w)-\KK_n(z,w)=\frac{Q_n(z)Q_n(w)}{h_n},
\end{equation}
by the orthogonal decomposition of the polynomials of degree at most $n$.
For a basis of the polynomials of degree less than $N$ with Gram matrix
$M$, the kernel equals $\Upsilon(z)^tM^{-1}\Upsilon(w)$, where
$\Upsilon(z)$ is the vector of values of the basis at $z$. Put
$\Delta_n=1+b\KK_n(c,c)$, and when $Q_n(c)\ne0$ put
$A_n(z)=Q_n(T(z))/Q_n(c)$.

\begin{lemma}\label{lem:kernel}
Let $n\ge1$ with $H_n\ne0$. Then
\[
H_{2n}=(-1)^nH_n^2\Delta_n,\qquad H_{2n+1}=(-1)^nH_n^2Q_n(c)^2.
\]
If $\Delta_n\ne0$, then
\[
\KK_{2n}(z,w)=(b+z+w)\KK_n(Tz,Tw)-\frac{(b+z)(b+w)\KK_n(Tz,c)\KK_n(c,Tw)}{\Delta_n}.
\]
If $Q_n(c)\ne0$, then
\[
\begin{split}
\KK_{2n+1}(z,w)={}&(b+z+w)\KK_n(Tz,Tw)-(b+z)\KK_n(Tz,c)A_n(w)\\
&-(b+w)\KK_n(Tw,c)A_n(z)+\Delta_nA_n(z)A_n(w).
\end{split}
\]
Here $Tz$ stands for $T(z)$.
\end{lemma}

\begin{proof}
\emph{Even order.} The polynomials of degree less than $2n$ are $U(T)+xV(T)$
with $U,V$ of degree less than $n$. In the coefficients $(u,v)$ of $U$ and
$V$, formula~\eqref{eq:gram} gives the Gram matrix $M_0+\hat e\hat e^t$,
where $M_0=\Omega\otimes B_n$ with $\Omega=\left(\begin{smallmatrix}0&1\\1&-b\end{smallmatrix}\right)$,
and $\hat e=(\pi_n(c),0)$. Since $\det \Omega=-1$ and $\Omega^{-1}=\left(\begin{smallmatrix}b&1\\1&0\end{smallmatrix}\right)$,
we have $\det M_0=(-1)^nH_n^2$ and
$\hat e^tM_0^{-1}\hat e=b\KK_n(c,c)$. The determinant lemma for a rank-one
update gives $H_{2n}=(-1)^nH_n^2\Delta_n$. The values of the basis at $z$
are $\Upsilon(z)=(\pi_n(Tz),z\pi_n(Tz))$. Hence
$\Upsilon(z)^tM_0^{-1}\Upsilon(w)=(b+z+w)\KK_n(Tz,Tw)$ and
$\Upsilon(z)^tM_0^{-1}\hat e=(b+z)\KK_n(Tz,c)$. The Sherman--Morrison
formula gives the kernel.

\emph{Odd order.} Now $\deg U\le n$ and $\deg V<n$. Write
$U=U_0+tQ_n$ with $\deg U_0<n$ and $t\in\kk$. Since $\LL(Q_nV)=0$, the
moment part of~\eqref{eq:gram} involves only $U_0$ and $V$. If $Q_n(c)=0$,
the coordinate $t$ does not occur and $H_{2n+1}=0$, in accordance with the
formula. Otherwise replace $t$ by $u=U(c)=U_0(c)+tQ_n(c)$. This change of
coordinates has determinant $Q_n(c)$, and in the coordinates $(U_0,u,V)$
the Gram matrix is block diagonal with blocks $(1)$ and $\Omega\otimes B_n$.
This gives $H_{2n+1}$. The values at $z$ are
$U_0(Tz)-U_0(c)A_n(z)+uA_n(z)+zV(Tz)$. Inverting the two blocks and
expanding gives the kernel.
\end{proof}

\subsection{The family \texorpdfstring{$(x-1)(x+b+1)$}{(x-1)(x+b+1)} with \texorpdfstring{$b\ge2$}{b>=2}}
For this family the orbit of $0$ is a cycle of length $2$. So the kernel
recursion of Lemma~\ref{lem:kernel} involves only kernel values at the two
points of the cycle. We follow these values through the recursion, and we
show by induction that they stay in a region where nothing vanishes.

Let $T=(x-1)(x+b+1)=x^2+bx-(b+1)$, with $b\in\Z$, $b\ge2$, and $\kk=\Q$.
Then $c=-(b+1)$, $T(c)=0$ and $T(0)=c$, so the orbit of $0$ is the cycle
$\{0,c\}$, and $b+c=-1$. Put
\[
u_n=\KK_n(c,0),\qquad v_n=\KK_n(0,0),\qquad \alpha_n=\frac{Q_n(0)}{Q_n(c)}
\]
when defined. Then $A_n(c)=\alpha_n$ and $A_n(0)=1$. Substituting into
Lemma~\ref{lem:kernel} gives, for $m\ge1$,
\begin{equation}\label{eq:F2rec}
\begin{array}{lll}
u_{2m}=-u_m/\Delta_m,&v_{2m}=1-1/\Delta_m,&\Delta_{2m}=1-b(b+2)v_m-bu_m^2/\Delta_m,\\[2pt]
u_{2m+1}=\alpha_m,&v_{2m+1}=1,&\Delta_{2m+1}=1-b(b+2)v_m+2b\alpha_mu_m+b\Delta_m\alpha_m^2,
\end{array}
\end{equation}
whenever $\Delta_m\ne0$, respectively $Q_m(c)\ne0$. For instance
$\KK_{2m}(c,c)=-(b+2)v_m-u_m^2/\Delta_m$, since $b+2c=-b-2$.

The formulas~\eqref{eq:F2rec} need the ratio $\alpha_m$, which involves the
orthogonal polynomial $Q_m$ itself. This ratio can be read from the kernel
values at two consecutive orders. We therefore run the induction over
pairs of consecutive orders. Consider two consecutive orders $n,n+1$ with $n\ge1$. One of them is even,
say $2m$, and the other is odd. Write $(u^{\rm e},\Delta^{\rm e})$ and
$(u^{\rm o},\Delta^{\rm o})$ for the values at the even and the odd order,
and put $\gamma=\Delta_m$. Suppose the kernels of orders $n$ and $n+1$
exist and $\gamma\ne0$. Then $v^{\rm o}-v^{\rm e}=1/\gamma$. By
\eqref{eq:CD} at the points $(0,0)$ and $(c,0)$, $Q_n(0)\ne0$, and
$Q_n(c)\ne0$ exactly when $u^{\rm o}\ne u^{\rm e}$. In that case, in both
parities,
\begin{equation}\label{eq:F2edge}
\alpha_n=\frac1{\gamma(u^{\rm o}-u^{\rm e})},\qquad
\Delta^{\rm o}-\Delta^{\rm e}=b\gamma\bigl(u^{\rm o}-u^{\rm e}\bigr)^2 .
\end{equation}
Indeed, if $n$ is even, then $v_{n+1}-v_n=1/\gamma=Q_n(0)^2/h_n$ and
$u_{n+1}-u_n=u^{\rm o}-u^{\rm e}=Q_n(c)Q_n(0)/h_n$. If $n$ is odd, both
differences change sign. The second formula follows from
$\Delta_{n+1}-\Delta_n=bQ_n(c)^2/h_n=b(u_{n+1}-u_n)^2/(v_{n+1}-v_n)$.

The pair of orders $(n,n+1)$ has the two children $(2n,2n+1)$ and
$(2n+1,2n+2)$. For the first child choose $(u,\Delta,v)=(u_n,\Delta_n,v_n)$,
for the second $(u_{n+1},\Delta_{n+1},v_{n+1})$, and let $\alpha=\alpha_n$.
By~\eqref{eq:F2rec} and~\eqref{eq:F2edge} the child has the data
\begin{equation}\label{eq:F2child}
u'^{\rm e}=-\frac u\Delta,\quad u'^{\rm o}=\alpha,\quad
\Delta'^{\rm e}=1-b(b+2)v-\frac{bu^2}\Delta,\quad
\Delta'^{\rm o}=\Delta'^{\rm e}+b\Delta\bigl(u'^{\rm o}-u'^{\rm e}\bigr)^2,\quad
\gamma'=\Delta,
\end{equation}
and its ratio is $\alpha'=1/(\Delta\alpha+u)$ if $\Delta\alpha+u\ne0$.
The child kernels exist when $\Delta\ne0$ at both members of the parent and
$\alpha$ exists, by Lemma~\ref{lem:kernel}.

\begin{theorem}\label{thm:F2}
For every integer $b\ge2$ and every $e\ge0$, $H_e\bigl((x-1)(x+b+1)\bigr)\ne0$.
\end{theorem}

\begin{proof}
We prove by induction that for every pair $(n,n+1)$ with $n\ge2$ the
kernels exist, $\gamma\ne0$, $\alpha_n$ exists and is non-zero, $v\ge
b/(b+1)$ at both members, and each member satisfies
\begin{equation}\label{eq:F2inv}
\Delta\le-2,\qquad \frac{u^2}{-\Delta}\le\frac1b,\qquad |u\alpha_n|\le\frac12,\qquad
\Delta+\frac u{\alpha_n}\le-2 .
\end{equation}

\emph{Base.} We have $\KK_1=1$, $Q_1=x-1$, $Q_1(c)=-(b+2)$, $\alpha_1=1/(b+2)$,
$\Delta_1=b+1$, $u_1=v_1=1$. By~\eqref{eq:F2rec},
\[
\begin{gathered}
u_2=-\frac1{b+1},\quad v_2=\frac b{b+1},\quad \Delta_2=\frac1{b+1}-b(b+2),\\
u_3=\frac1{b+2},\quad v_3=1,\quad \Delta_3=\Delta_2+\frac{b(2b+3)^2}{(b+1)(b+2)^2},
\end{gathered}
\]
and $u_4=-u_2/\Delta_2$, $v_4=1-1/\Delta_2$,
$\Delta_4=1-b(b+2)\tfrac b{b+1}-bu_2^2/\Delta_2$. By~\eqref{eq:F2edge},
$\alpha_2=(b+2)/(2b+3)$ with $\gamma=\Delta_1$, and
$\alpha_3=-(b+2)/(b+1)^2$ with $\gamma=\Delta_2$. Since $b(b+2)\ge8$ we get
$\Delta_2\le-23/3$. Since $4(b+1)(b+2)^2-b(2b+3)^2=8b^2+23b+16>0$, we get
$\Delta_3<\Delta_2+4\le-11/3$. As $bu_2^2/(-\Delta_2)\le1$ and
$b^2(b+2)/(b+1)\ge16/3$, we get $\Delta_4\le-10/3$. Also
$|u_2|,|u_3|,|u_4|\le1/(b+1)$, so $u^2/(-\Delta)\le1/b$ and
$|u\alpha|<1/2$ at orders $2,3,4$, since $|\alpha_2|,|\alpha_3|<1$. The
quantities $u_2/\alpha_2$ and $u_3/\alpha_3$ are negative, while
$u_3/\alpha_2=(2b+3)/(b+2)^2<1$ and
$u_4/\alpha_3=(b+1)/((b+2)(-\Delta_2))<1$. This gives
$\Delta+u/\alpha\le-2$ at both members of the pairs $n=2$ and $n=3$.
Finally $v_2=b/(b+1)$, $v_3=1$ and $v_4>1$. The orders $1$ to $4$ have
$H_1=1$, $H_2=-H_1^2\Delta_1=-(b+1)$, $H_3=-H_1^2Q_1(c)^2=-(b+2)^2$ and
$H_4=H_2^2\Delta_2$, all non-zero, so the kernels exist.

\emph{Propagation.} Let the pair $(n,n+1)$ with $n\ge2$ satisfy the claim,
and choose a member $(u,\Delta,v)$. Since $v\ge b/(b+1)$ and
$bu^2/(-\Delta)\le1$, we get $\Delta'^{\rm e}\le2-16/3<-2$. Since $b>0$
and $\Delta<0$, also $\Delta'^{\rm o}\le\Delta'^{\rm e}$. The number
$\Delta\alpha+u=\alpha(\Delta+u/\alpha)$ is non-zero, so $\alpha'$ exists,
and it is non-zero. From $u'^{\rm e}/\alpha'=-u\alpha-u^2/\Delta$,
\[
\Delta'^{\rm e}+\frac{u'^{\rm e}}{\alpha'}=1-b(b+2)v-u\alpha-\frac{(b+1)u^2}\Delta
\le1-\frac{16}3+\frac12+\frac{b+1}b\le-\frac73 .
\]
Since $1/\alpha'=\Delta(u'^{\rm o}-u'^{\rm e})$, we have
$(u'^{\rm o}-u'^{\rm e})/\alpha'=\Delta(u'^{\rm o}-u'^{\rm e})^2$, and so
\[
\Delta'^{\rm o}+\frac{u'^{\rm o}}{\alpha'}=\Delta'^{\rm e}+\frac{u'^{\rm e}}{\alpha'}+(b+1)\Delta\bigl(u'^{\rm o}-u'^{\rm e}\bigr)^2
\le\Delta'^{\rm e}+\frac{u'^{\rm e}}{\alpha'} .
\]
Next, using $-\Delta\ge2$ and $-\Delta'^{\rm e}\ge10/3$,
\[
\frac{(u'^{\rm e})^2}{-\Delta'^{\rm e}}=\frac{u^2}{-\Delta}\cdot\frac1{-\Delta}\cdot\frac1{-\Delta'^{\rm e}}
\le\frac1b\cdot\frac12\cdot\frac3{10}\le\frac1{4b}.
\]
Write $u'^{\rm o}=u'^{\rm e}+(u'^{\rm o}-u'^{\rm e})$ and
$-\Delta'^{\rm o}=(-\Delta'^{\rm e})+b(-\Delta)(u'^{\rm o}-u'^{\rm e})^2$. The
Cauchy--Schwarz inequality $(x+y)^2/(X+Y)\le x^2/X+y^2/Y$ for $X,Y>0$ gives
\[
\frac{(u'^{\rm o})^2}{-\Delta'^{\rm o}}\le\frac1{4b}+\frac1{b(-\Delta)}\le\frac3{4b}.
\]
Finally $u'^{\rm o}\alpha'=1/(\Delta+u/\alpha)$ and
$u'^{\rm e}\alpha'=1/(\Delta+u/\alpha)-1/\Delta$. Both inverses lie in
$[-\tfrac12,0)$, so both products have modulus at most $\tfrac12$. The new
$\gamma'=\Delta$ is at most $-2$, and the $v$-values of the child are $1$
and $1-1/\Delta>1$. This proves the claim for both children.

Every pair $(n,n+1)$ with $n\ge4$ is a child of the pair
$(\lfloor n/2\rfloor,\lfloor n/2\rfloor+1)$, and $\lfloor n/2\rfloor\ge2$.
So the claim holds for all $n\ge2$. Hence $\Delta_n\ne0$ and $Q_n(c)\ne0$
for every $n\ge1$, and Lemma~\ref{lem:kernel} gives $H_e\ne0$ for every
$e$ by induction.
\end{proof}

The bounds use $b\ge2$ in several places. For $b<0$ the inequality
$\Delta'^{\rm o}\le\Delta'^{\rm e}$ fails, and for $b=1$ the bound
$b^2(b+2)/(b+1)\ge16/3$ fails. The exceptional members $b=-4,-2,-1,1$ have
their first zero at the orders $6$, $3$, $2$ and $17$, where respectively
$\Delta_3$, $Q_1(c)$, $\Delta_1$ and $Q_8(c)$ vanish.

\section{The map \texorpdfstring{$x^2-1$}{x\^{}2-1}}\label{sec:minus}

This section proves Theorem~\ref{thm:minus}. The map $x^2-1$ is the member
$b=0$ of the family of Section~\ref{sec:split}, but the inequalities used
there fail for $b=0$. We use instead the exact arithmetic of the kernel
values at $0$ and $c$. They form pairs of rationals, which we first study
on their own.

\subsection{A set of pairs of rationals}
We shall see in Theorem~\ref{thm:induction} that, under doubling of the
index, pairs of consecutive values of the kernel at the point $(0,c)$ are
transformed, up to sign, by two explicit maps. The recursion for the
orthogonal polynomials could break down only if one of these maps
produced a pair with equal coordinates. This subsection shows
that this never happens. It is elementary and self-contained. For
rationals $x\ne y$ put
\[
\sA(x,y)=\Bigl(\frac1{y-x},\,x\Bigr),\qquad
\sB(x,y)=\Bigl(\frac1{y-x},\,y\Bigr).
\]
Let $\mathcal R$ be the smallest set of pairs of rationals that contains
$(1,-1)$ and $(-1,1)$ and contains $\sA(x,y)$ and $\sB(x,y)$ whenever it
contains $(x,y)$ with $x\ne y$. We call the elements of $\mathcal R$
reachable, and $(1,-1)$, $(-1,1)$ the base pairs. The distance of a
reachable pair is the least number of moves $\sA,\sB$ that produce it from
a base pair. Both moves commute with $(x,y)\mapsto(-x,-y)$, since
$1/(-y+x)=-1/(y-x)$. As the base pairs are exchanged by this map,
$\mathcal R=-\mathcal R$.

\begin{lemma}\label{lem:coprime}
Let $(x,y)$ be reachable, and write $x=p/q$, $y=s/w$ in lowest terms with
$q,w>0$. Then $x\ne0$, $y\ne0$, $\gcd(q,w)=1$, and $w$ divides $p$.
\end{lemma}

\begin{proof}
At the base pairs $q=w=1$ and $p=\pm1$. Suppose the statement holds for
$(x,y)$ with $x\ne y$. Then $y-x=(sq-pw)/(qw)$ and $1/(y-x)=qw/(sq-pw)$.
Since $p$ and $w$ are prime to $q$, so is $sq-pw$. Since $s$ and $q$ are
prime to $w$, so is $sq-pw$. Hence $1/(y-x)=\pm qw/|sq-pw|$ is in lowest
terms, with numerator $\pm qw\ne0$ and denominator $|sq-pw|$ prime to $q$
and to $w$. The pair $\sA(x,y)$ has second denominator $q$, and $q$
divides $qw$. The pair $\sB(x,y)$ has second denominator $w$, and $w$
divides $qw$. Both coordinates of each new pair are non-zero.
\end{proof}

A reachable pair that is not a base pair is obtained by a last move from a
reachable pair of smaller distance. Since its coordinates are non-zero,
that pair is one of
\[
\sA^{-1}(x,y)=\Bigl(y,\,y+\frac1x\Bigr),\qquad
\sB^{-1}(x,y)=\Bigl(y-\frac1x,\,y\Bigr).
\]

\begin{lemma}\label{lem:descentpairs}
Let $\mathcal S$ be the set of pairs $(p/q,m)$ with $m\in\Z$, $m\ge2$, and
$p/q>1$ in lowest terms with $q>0$ and $p>m$. No element of $\mathcal S$
is reachable.
\end{lemma}

\begin{proof}
Suppose some element of $\mathcal S$ is reachable, and take one of least
distance. It is not a base pair, since its second coordinate is at least
$2$. Its $\sA$-predecessor is $(m,(mp+q)/p)$. The fraction $(mp+q)/p$ is
in lowest terms with denominator $p$. By Lemma~\ref{lem:coprime}, $p$
would divide $m$, which is impossible as $0<m<p$. Its $\sB$-predecessor is
$((mp-q)/p,m)$, again in lowest terms. Since $m-1\ge1$ and $p>q$, we have
$mp-q>p>m$, so $(mp-q)/p>1$ and the numerator exceeds $m$. This pair lies
in $\mathcal S$ and has smaller distance, a contradiction.
\end{proof}

\begin{proposition}\label{prop:diag}
No reachable pair has equal coordinates.
\end{proposition}

\begin{proof}
Suppose $(t,t)$ is reachable. By Lemma~\ref{lem:coprime} its two
denominators are equal and coprime, so $t$ is a non-zero integer. As
$\mathcal R=-\mathcal R$ we may assume $t\ge1$. The pair $(t,t)$ is not a
base pair, so one of its predecessors is reachable.

Let $t\ge2$. The $\sB$-predecessor is $((t^2-1)/t,t)$. It lies in
$\mathcal S$, since $t^2-1>t$, and is not reachable by
Lemma~\ref{lem:descentpairs}. The $\sA$-predecessor is $P_t=(t,t+1/t)$. It
is not a base pair, and $\sB(P_t)=P_t$. A shortest sequence of moves
producing $P_t$ can therefore not end with $\sB$, and it ends with $\sA$
applied to $\sA^{-1}(P_t)=(t+1/t,\,t+2/t)$. The denominators of these
coordinates are $t$ and $t/\gcd(t,2)$. By Lemma~\ref{lem:coprime} they are
coprime, so $t=2$. But $(5/2,3)$ lies in $\mathcal S$. This contradicts
Lemma~\ref{lem:descentpairs}.

Let $t=1$. The $\sB$-predecessor $(0,1)$ is excluded by
Lemma~\ref{lem:coprime}. The $\sA$-predecessor is $(1,2)$. It is not a base
pair, and $\sB(1,2)=(1,2)$. As before, a shortest sequence producing
$(1,2)$ ends with $\sA$ applied to $\sA^{-1}(1,2)=(2,3)$. The pair $(2,3)$
is not a base pair. Its $\sA$-predecessor $(3,7/2)$ violates
Lemma~\ref{lem:coprime}, since $2$ does not divide $3$. Its
$\sB$-predecessor $(5/2,3)$ lies in $\mathcal S$. So $(2,3)$ is not
reachable, a contradiction.
\end{proof}

\subsection{Index doubling of the orthogonal polynomials}
Here $\kk=\Q$, $b=0$ and $c=-1$, so $T(x)=x^2-1$. The critical point $0$
satisfies $T(0)=c$ and $T(c)=0$. The first coefficients of $G$ are
$g_1=g_2=1$, $g_3=0$. We express the orthogonal polynomials of $\LL$ of
index $2n$ and $2n+1$ through those of index $n$, and the pairs above show
that this recursion never stops.

A monic polynomial $Q_j$ of degree $j$ is orthogonal if $\langle
Q_j,F\rangle=0$ for every $F$ of degree less than $j$. If
$Q_0,\dots,Q_j$ exist, their Gram matrix is diagonal with entries
$h_i=\langle Q_i,Q_i\rangle$, and $H_{j+1}=h_0h_1\cdots h_j$. If moreover
$h_0,\dots,h_j\ne0$, put
\[
r_i=Q_i(0),\quad q_i=Q_i(c),\quad
\KK_{j+1}(z,w)=\sum_{i\le j}\frac{Q_i(z)Q_i(w)}{h_i},\quad
\kappa_j=\KK_{j+1}(0,c).
\]
The kernel
$\KK_{j+1}(\cdot,c)$ is a polynomial of degree at most $j$, with coefficient
$q_j/h_j$ in degree $j$. For every polynomial $P$ of degree at most $j$,
\begin{equation}\label{eq:repro}
\LL\bigl(\KK_{j+1}(\cdot,c)\,P\bigr)=P(c).
\end{equation}
When $q_i\ne0$ we write $\alpha_i=r_i/q_i$. For $j\ge1$ let $\Pi_j$ be the
pair $\{\kappa_{j-1},\kappa_j\}$ written with the even index first. So
$\Pi_j=(\kappa_{j-1},\kappa_j)$ for odd $j$ and $\Pi_j=(\kappa_j,\kappa_{j-1})$
for even $j$.

\begin{theorem}\label{thm:induction}
For every $n\ge1$ the following holds. The orthogonal polynomials
$Q_0,\dots,Q_{2n-1}$ exist. For $j\le2n-1$ we have $r_jq_j\ne0$ and
$h_j=(-1)^jr_j^2$. For $1\le j\le2n-1$ the pair $\Pi_j$ is reachable. For
$2i+1\le2n-1$ we have $\kappa_{2i+1}=-\kappa_i$.
\end{theorem}

\begin{proof}
We argue by induction on $n$. For $n=1$ we have $Q_0=1$ and $Q_1=x-1$,
since $\langle1,x-1\rangle=g_2-g_1=0$. By~\eqref{eq:gram} with
$Q_1=U(T)+xV(T)$, $U=-1$, $V=1$, we get $h_0=g_1=1$ and
$h_1=U(c)^2+2\LL(UV)=1-2g_1=-1$. Further $r_0=q_0=1$, $r_1=-1$,
$q_1=Q_1(-1)=-2$, so $h_j=(-1)^jr_j^2$ for $j=0,1$. Then $\kappa_0=1$ and
$\kappa_1=1+r_1q_1/h_1=-1$. So $\Pi_1=(1,-1)$ is a base pair, and
$\kappa_1=-\kappa_0$.

Assume the statement for some $n\ge1$. Since $n\le2n-1$, the kernels
$\KK_{n}$ and $\KK_{n+1}$ are defined. From $h_n=(-1)^nr_n^2$ we get
\[
\kappa_n-\kappa_{n-1}=\frac{r_nq_n}{h_n}=\frac{(-1)^n}{\alpha_n}.
\]
Write $\Pi_n=(x_n,y_n)$. In both parities this says $x_n-y_n=1/\alpha_n$.
We define
\begin{align*}
Q_{2n}&=Q_n(T)-q_n\,x\,\KK_{n}(T,c),\\
Q_{2n+1}&=\frac{h_n}{q_n}\Bigl(x\,\KK_{n+1}(T,c)-\frac{Q_n(T)}{q_n}\Bigr).
\end{align*}
The first polynomial is monic of degree $2n$, because $x\KK_{n}(T,c)$ has
degree at most $2n-1$. The second is monic of degree $2n+1$, because
$\KK_{n+1}(\cdot,c)$ has degree $n$ with leading coefficient $q_n/h_n$.

\emph{Orthogonality.} A polynomial of degree less than $2n$ is
$F=U(T)+xV(T)$ with $\deg U,\deg V\le n-1$. Then $\LL(Q_nV)=0$, and
by~\eqref{eq:gram} and~\eqref{eq:repro},
\[
\langle Q_{2n},F\rangle=q_nU(c)+\LL(Q_nV)-q_n\LL\bigl(\KK_{n}(\cdot,c)U\bigr)
=q_nU(c)-q_nU(c)=0.
\]
A polynomial of degree at most $2n$ has $\deg U\le n$ and $\deg V\le
n-1$. Again $\LL(Q_nV)=0$, and the bracket in $Q_{2n+1}$ satisfies
\[
\Bigl\langle x\KK_{n+1}(T,c)-\frac{Q_n(T)}{q_n},F\Bigr\rangle
=-U(c)-\frac{\LL(Q_nV)}{q_n}+\LL\bigl(\KK_{n+1}(\cdot,c)U\bigr)=-U(c)+U(c)=0.
\]

\emph{Norms and values at $0$.} Orthogonality of $Q_n$ gives
$\LL(Q_n\KK_{n}(\cdot,c))=0$, and~\eqref{eq:repro} gives
$\LL(Q_n\KK_{n+1}(\cdot,c))=q_n$. So~\eqref{eq:gram} gives
\begin{align*}
h_{2n}&=q_n^2-2q_n\LL\bigl(Q_n\KK_{n}(\cdot,c)\bigr)=q_n^2,\\
h_{2n+1}&=\Bigl(\frac{h_n}{q_n}\Bigr)^2\Bigl(1-\frac{2}{q_n}\LL\bigl(Q_n\KK_{n+1}(\cdot,c)\bigr)\Bigr)
=-\Bigl(\frac{h_n}{q_n}\Bigr)^2.
\end{align*}
Since $T(0)=c$, evaluation at $0$ gives $r_{2n}=q_n$ and
$r_{2n+1}=-h_n/q_n$. Both are non-zero, and $h_j=(-1)^jr_j^2$ for
$j=2n,2n+1$.

\emph{Values at $c$.} Since $T(c)=0$ and $c=-1$,
\[
q_{2n}=r_n+q_n\kappa_{n-1},\qquad
q_{2n+1}=-\frac{h_n}{q_n}\bigl(\kappa_n+\alpha_n\bigr).
\]
Hence
\begin{equation}\label{eq:ratios}
\frac{q_{2n}}{r_{2n}}=\alpha_n+\kappa_{n-1},\qquad
\frac{q_{2n+1}}{r_{2n+1}}=\alpha_n+\kappa_n.
\end{equation}

\emph{Kernel values.} Since $h_j=r_j^2$ for even $j$ and $h_j=-r_j^2$ for
odd $j$, we have $\kappa_j-\kappa_{j-1}=\pm q_j/r_j$. With the induction
hypothesis $\kappa_{2n-1}=-\kappa_{n-1}$ and~\eqref{eq:ratios},
\[
\kappa_{2n}=\kappa_{2n-1}+\frac{q_{2n}}{r_{2n}}=\alpha_n,\qquad
\kappa_{2n+1}=\kappa_{2n}-\frac{q_{2n+1}}{r_{2n+1}}=-\kappa_n.
\]
These identities need only $h_{2n},h_{2n+1}\ne0$.

\emph{New pairs.} We get $\Pi_{2n}=(\kappa_{2n},\kappa_{2n-1})=(\alpha_n,-\kappa_{n-1})$
and $\Pi_{2n+1}=(\kappa_{2n},\kappa_{2n+1})=(\alpha_n,-\kappa_n)$. Since
$x_n-y_n=1/\alpha_n$, we have $1/(y_n-x_n)=-\alpha_n$. Hence
$-\sA(\Pi_n)=(\alpha_n,-x_n)$ and $-\sB(\Pi_n)=(\alpha_n,-y_n)$. As
$\{x_n,y_n\}=\{\kappa_{n-1},\kappa_n\}$, the pairs $\Pi_{2n}$ and
$\Pi_{2n+1}$ are $-\sA(\Pi_n)$ and $-\sB(\Pi_n)$ in some order. They are
reachable, because $\mathcal R=-\mathcal R$. By
Proposition~\ref{prop:diag} their coordinates differ, that is,
$\alpha_n\ne-\kappa_{n-1}$ and $\alpha_n\ne-\kappa_n$. By~\eqref{eq:ratios},
$q_{2n}\ne0$ and $q_{2n+1}\ne0$. This is the statement for $n+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minus}]
By Theorem~\ref{thm:induction} all $Q_j$ exist, and every $r_j$ is
non-zero. Hence
\[
H_e(x^2-1)=\prod_{j<e}h_j=(-1)^{e(e-1)/2}\Bigl(\prod_{j<e}r_j\Bigr)^2 .
\]
The coefficients $g_k$ are integers, so $H_e$ is an integer. A rational
number whose square is an integer is an integer. So
$(-1)^{e(e-1)/2}H_e$ is the square of a non-zero integer.
\end{proof}

\begin{remark}
Beyond the base case, the proof uses $c=-1$ only in the computation of
$q_{2n}$ and $q_{2n+1}$, where $T(c)=0$. For $T=x^2+1$ already
$q_1=Q_1(1)=0$, and the recursion does not start. The identities
$h_{2n}=q_n^2$ and $h_{2n+1}=-(h_n/q_n)^2$ hold whenever $b=0$ and
$h_0,\dots,h_n$ and $q_n$ are non-zero. They are the case $b=0$ of
Lemma~\ref{lem:kernel}.
\end{remark}

\section{Bordered Hankel determinants and the map \texorpdfstring{$x^2-2$}{x\^{}2-2}}\label{sec:plus}

For $x^2+1$ and $x^2-2$ some Hankel determinants vanish over $\Q$ or
modulo a prime, so the orthogonal polynomials are not defined in every
degree. We work instead with determinants, which need no division. The
splitting of Lemma~\ref{lem:split} sends an evaluation at a point $z$ to
an evaluation at $T(z)$. So Hankel matrices bordered by evaluation rows at
points of the orbit of $c$ form a family that is closed under doubling of
the order. We prove a doubling identity for this family, and then apply it
to $x^2-2$, where the orbit of the critical value has only two points. In this section $\kk$
is any field, $b=0$ and $c\in\kk$, so $T(x)=x^2+c$.

\subsection{A doubling identity}
Let $Z=\{T^{\circ k}(c):k\ge0\}$ be the forward orbit of the critical
value $c$. We order $Z$ by first appearance: $z\prec z'$ if $z$ appears
first in the sequence $c,T(c),T^{\circ2}(c),\dots$. Let $N\ge0$ and let
$\Sigma\subseteq Z$ be a finite subset with $|\Sigma|\le N$. We write $D(N,\Sigma)$ for
the determinant of the $N\times N$ matrix with the rows
\[
(g_{i+j+1})_{0\le i<N}\quad(0\le j<N-|\Sigma|),\qquad
(1,z,z^2,\dots,z^{N-1})\quad(z\in \Sigma).
\]
The evaluation rows are taken in increasing order of $z$. Thus
$D(N,\emptyset)=H_N$ and $D(N,\{z\})=D(N,z)$. In terms of linear forms,
$D(N,\Sigma)=\det(\Lambda(x^i))$, where $\Lambda$ runs over the forms
$\LL(x^j\,\cdot\,)$, $j<N-|\Sigma|$, and then over the evaluations at the
points of $\Sigma$. Replacing the basis $x^i$ by monic polynomials of degrees
$0,1,\dots,N-1$ does not change the determinant. Replacing the forms
$\LL(x^j\,\cdot\,)$ by $\LL(P_j\,\cdot\,)$ with $P_j$ monic of degree $j$
does not change it either. Both changes are unitriangular.

The doubling identity is a Laplace expansion. It writes a bordered
determinant of order $N$ as a sum of products of two bordered determinants
of order about $N/2$. The terms are indexed by the choice of rows that go
to the first factor, and the main work is to keep track of signs. We set
up the notation for this. Fix $N=2m+\eps$ with $\eps\in\{0,1\}$ and
$\Sigma\subseteq Z$ with $s=|\Sigma|\le N-1$. Put $\phi=\lfloor(N-s)/2\rfloor$ and $\psi=\lceil(N-s)/2\rceil$, so
that $\psi\ge1$. Let $*$ be a symbol for the row $\LL(\,\cdot\,)$. A
labeling is a map $\tau\colon\{*\}\cup \Sigma\to\{U,V\}$ that takes the value
$U$ exactly $\eps+\lceil(s-\eps)/2\rceil$ times. For a labeling put
$\beta=1$ if $\tau(*)=U$ and $\beta=0$ otherwise. Let $n_U$ be the number
of $z\in \Sigma$ with $\tau(z)=U$. Let $\chi(\tau)$ be the number of pairs
$z\prec z'$ in $\Sigma$ with $\tau(z)=V$ and $\tau(z')=U$. Let $L_U$ be the
sequence that starts with $c$ if $\beta=1$ and continues with $T(z)$ for
the $z\in \Sigma$ with $\tau(z)=U$, in increasing order of $z$. Let $L_V$ be the
sequence that starts with $c$ if $\beta=1$ and continues with $T(z)$ for
the $z\in \Sigma$ with $\tau(z)=V$, in increasing order of $z$. For a sequence
$L$ of points of $Z$ let $\inv L$ be the number of pairs of entries of $L$
out of order for $\prec$. Call $\tau$ admissible if neither $L_U$ nor $L_V$
has a repeated entry and $\tau(z)=U$ whenever $z=0$. For admissible $\tau$
let $\Sigma_U$ and $\Sigma_V$ be the sets of entries of $L_U$ and $L_V$. These are
subsets of $Z$, since $Z$ contains $c$ and is mapped into itself by $T$.

\begin{proposition}\label{prop:doubling}
With this notation,
\begin{equation}\label{eq:doubling}
D(2m+\eps,\Sigma)=\sum_{\tau}(-1)^{\theta(\tau)}\,\omega(\tau)\,D(m+\eps,\Sigma_U)\,D(m+\beta,\Sigma_V),
\end{equation}
where $\tau$ runs over the admissible labelings,
$\omega(\tau)=\prod_{z\in \Sigma,\ \tau(z)=V}z^{1-2\beta}$, and
\begin{multline}\label{eq:sign}
\theta(\tau)=\tbinom m2+\eps m+\phi(\psi-1)-\tbinom\psi2+(\psi-1)n_U+(1-\beta)(\phi+n_U)\\
+\beta(\phi+\psi-1)+\chi(\tau)+\inv L_U+\inv L_V .
\end{multline}
\end{proposition}

\begin{proof}
\emph{The basis.} The polynomials $T^k$ and $xT^k$ are monic of degrees
$2k$ and $2k+1$. Among degrees below $N$ there are $m+\eps$ of the first
kind and $m$ of the second. Order them as $T^0,\dots,T^{m+\eps-1}$, then
$xT^0,\dots,xT^{m-1}$. Compared with the order by degree this costs the
sign of a permutation with $\sum_{i<m}(m+\eps-1-i)=\binom m2+\eps m$
inversions. In the new basis a polynomial is $U(T)+xV(T)$. The first
$m+\eps$ columns record $U$ in the basis $y^k$, and the last $m$ columns
record $V$.

\emph{The rows.} Put $w=y-c$. Apply~\eqref{eq:split} to $x^{2k}F$ and
$x^{2k+1}F$. Since $x^{2k}F=(w^kU)(T)+x(w^kV)(T)$ and
$x^{2k+1}F=(w^{k+1}V)(T)+x(w^kU)(T)$, and $w(c)=0$, we get
\[
\LL(x^{2k+1}F)=\LL(w^kU),\quad \LL(x^{2k}F)=[k=0]\,U(c)+\LL(w^kV),\quad
F(z)=U(T(z))+zV(T(z)).
\]
So the $\phi$ rows $\LL(x^{2k+1}\,\cdot\,)$ vanish on the last $m$ columns,
and the $\psi-1$ rows $\LL(x^{2k}\,\cdot\,)$, $k\ge1$, vanish on the first
$m+\eps$ columns. The row $\LL(\,\cdot\,)$ has $U$-part $U(c)$ and
$V$-part $\LL(V)$. The row of $z\in \Sigma$ has $U$-part $U(T(z))$ and $V$-part
$zV(T(z))$.

\emph{Laplace expansion.} Expand the determinant along the first $m+\eps$
columns. A term chooses $m+\eps$ rows for these columns. It vanishes
unless the chosen rows contain the $\phi$ rows $\LL(x^{2k+1}\,\cdot\,)$ and
none of the rows $\LL(x^{2k}\,\cdot\,)$, $k\ge1$. The remaining choice is
a labeling: $\tau(r)=U$ means that the row $r$ is chosen. The term is a
sign times the determinant of the $U$-parts of the chosen rows times the
determinant of the $V$-parts of the others. The sign is $(-1)^{n_\tau}$, where
$n_\tau$ is the number of pairs of rows in which an unchosen row lies above a
chosen one. The row $\LL(x^{2k}\,\cdot\,)$, $1\le k\le\psi-1$, lies above
the $\phi-k$ rows $\LL(x^{2k'+1}\,\cdot\,)$ with $k'\ge k$ and above the
$n_U$ chosen evaluation rows. If $\beta=0$, the row $\LL(\,\cdot\,)$ lies
above all $\phi+n_U$ chosen rows. Unchosen evaluation rows lie above chosen
ones in $\chi(\tau)$ pairs. Hence
$n_\tau=\phi(\psi-1)-\binom\psi2+(\psi-1)n_U+(1-\beta)(\phi+n_U)+\chi(\tau)$.

\emph{The first factor.} Its rows are, in order, the evaluation at $c$ if
$\beta=1$, the forms $\LL(w^k\,\cdot\,)$ for $k<\phi$, and the evaluations
at $T(z)$ for the chosen $z\in \Sigma$. Its columns are $y^k$, $k<m+\eps$. The
forms $\LL(w^k\,\cdot\,)$ may be replaced by $\LL(y^k\,\cdot\,)$. Moving
the evaluation at $c$ below the $\phi$ forms costs $(-1)^{\beta\phi}$, and
sorting the evaluation points costs $(-1)^{\inv L_U}$. The point $c$ comes
first in $\prec$ and adds no inversion. If $L_U$ has a repeated entry, two
rows coincide and the factor vanishes. Otherwise the factor is
$(-1)^{\beta\phi+\inv L_U}D(m+\eps,\Sigma_U)$.

\emph{The second factor, $\beta=0$.} Its rows are $\LL(w^k\,\cdot\,)$ for
$k<\psi$, followed by $z$ times the evaluation at $T(z)$ for the unchosen
$z\in \Sigma$. Its columns are $y^k$, $k<m$. Taking out the factors $z$ and
sorting the points gives $\omega(\tau)(-1)^{\inv L_V}D(m,\Sigma_V)$, or $0$ if
$L_V$ has a repeated entry.

\emph{The second factor, $\beta=1$.} Now the forms are $\LL(w^k\,\cdot\,)$
for $1\le k\le\psi-1$, and the $m$ columns may be taken to be
$w^0,\dots,w^{m-1}$. If an unchosen $z$ equals $0$, its row vanishes.
Otherwise we perform a Christoffel transformation. Consider the
$(m+1)\times(m+1)$ matrix $M'$ with columns $w^0,\dots,w^m$ and rows: the
evaluation at $c$, then $\LL(w^k\,\cdot\,)$ for $0\le k\le\psi-2$, then the
evaluations at $T(z)$ for the unchosen $z$. The evaluation at $c$ is the
row $(1,0,\dots,0)$, so $\det M'$ is the minor on the columns
$w^1,\dots,w^m$. In that minor the entry $\LL(w^k\cdot w^i)$ equals
$\LL(w^{k+1}w^{i-1})$, and the entry $(T(z)-c)^i$ equals
$z^2(T(z)-c)^{i-1}$, because $T(z)-c=z^2$. So the minor is the second
factor with each evaluation row multiplied by $z$. Hence the second factor
is $\prod z^{-1}\det M'$. Finally $M'$ is a matrix of the type defining
$D(m+1,\Sigma_V)$, after moving the evaluation at $c$ below the $\psi-1$ forms.
This gives $\omega(\tau)(-1)^{\psi-1+\inv L_V}D(m+1,\Sigma_V)$, or $0$ if $L_V$
has a repeated entry.

Collecting the four signs gives~\eqref{eq:sign}. Every term excluded by
admissibility vanishes. A row with $z=0$ unchosen vanishes also when
$\beta=0$, because of the factor $z$.
\end{proof}

\begin{corollary}\label{cor:H2m}
Over every field and for every $c$, with $T=x^2+c$,
\[
H_{2m}=(-1)^mH_m^2\quad(m\ge1),\qquad H_{2m+1}=(-1)^mD(m+1,c)^2\quad(m\ge0).
\]
\end{corollary}

\begin{proof}
For $\Sigma=\emptyset$ the only point to label is $*$. If $\eps=0$, then
$N-s=2m$, $\phi=\psi=m$, the labeling has no value $U$, and $\beta=0$.
Formula~\eqref{eq:sign} gives
$\theta(\tau)=\binom m2+m(m-1)-\binom m2+m=m^2$. If $\eps=1$, then
$\phi=m$, $\psi=m+1$, $\beta=1$, $\Sigma_U=\Sigma_V=\{c\}$, and
$\theta(\tau)=\binom m2+m+m^2-\binom{m+1}2+2m=m^2+2m$.
\end{proof}

Over $\Q$ with $c=1$ one has $H_3(x^2+1)=0$, because $g_3=g_4=g_5=0$. By
Corollary~\ref{cor:H2m}, $H_{3\cdot2^k}(x^2+1)=0$ for every $k\ge0$. These
are the zeros found numerically in~\cite[Section~8.2]{KrismanOrbits}.

\subsection{The Chebyshev map}
For $x^2-2$ the doubling identity has very few terms. It closes on four
integer sequences, and coprimality can be proved by induction on the
order. Let $\kk=\Q$ and $c=-2$, so $T(x)=x^2-2$ and $T(-2)=T(2)=2$. The orbit of
the critical value is $Z=\{-2,2\}$ with $-2\prec2$, and $0\notin Z$. The
first coefficients of $G$ are
\[
(g_1,\dots,g_8)=(1,1,0,3,0,8,0,23).
\]
Write
\[
H_N=D(N,\emptyset),\quad X_N=D(N,\{-2\}),\quad Y_N=D(N,\{2\}),\quad
W_N=D(N,\{-2,2\}).
\]
These are integers, defined for $N\ge0$, $N\ge1$, $N\ge1$ and $N\ge2$. The
first values are
\begin{equation}\label{eq:values}
\begin{array}{l|rrrr}
N&1&2&3&4\\\hline
H_N&1&-1&-9&1\\
X_N&1&-3&5&23\\
Y_N&1&1&-7&-25\\
W_N&&4&-16&-4
\end{array}
\end{equation}

\begin{proposition}\label{prop:cheb}
For $m\ge1$,
\begin{align*}
2X_{2m}&=(-1)^m(X_mW_{m+1}+2Y_mH_m),&
2X_{2m+1}&=(-1)^m(X_{m+1}W_{m+1}+2Y_{m+1}H_m),\\
2Y_{2m}&=(-1)^m(2Y_mH_m-X_mW_{m+1}),&
2Y_{2m+1}&=(-1)^m(2Y_{m+1}H_m-X_{m+1}W_{m+1}),
\end{align*}
and $W_{2m+1}=(-1)^m W_{m+1}^2$. For $m\ge2$, $W_{2m}=-4(-1)^m Y_m^2$.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:doubling}. The hypothesis $|\Sigma|\le N-1$ holds
in each case, for $W_{2m}$ because $m\ge2$. Every entry $T(z)$ of $L_U$
and $L_V$ equals $2$, and $c=-2$. So a sequence $L_U$ or $L_V$ has a
repeated entry exactly when it contains two entries $T(z)$. The table
lists the remaining labelings, the parity of $\theta(\tau)$
from~\eqref{eq:sign}, the weight and the product of determinants. In every
row $\inv L_U=\inv L_V=0$. The first column gives $\eps$ and $\Sigma$, with
$z\in\{-2,2\}$, and the base value is
$\binom m2+\eps m+\phi(\psi-1)-\binom\psi2$ modulo $2$.
\[
\begin{array}{llllll}
(\eps,\Sigma)&(\phi,\psi)&\text{base}&\tau(*),\ \tau\text{ on }\Sigma&\theta\bmod2&\omega\cdot\text{product}\\\hline
(0,\{z\})&(m-1,m)&m-1&U;\ z\mapsto V&m-1&z^{-1}X_mW_{m+1}\\
&&&V;\ z\mapsto U&m&Y_mH_m\\
(1,\{z\})&(m,m)&m&U;\ z\mapsto V&m+1&z^{-1}X_{m+1}W_{m+1}\\
&&&V;\ z\mapsto U&m&Y_{m+1}H_m\\
(0,\{-2,2\})&(m-1,m-1)&m-1&V;\ -2\mapsto U,\ 2\mapsto V&m-1&2\,Y_m^2\\
&&&V;\ -2\mapsto V,\ 2\mapsto U&m&-2\,Y_m^2\\
(1,\{-2,2\})&(m-1,m)&1&U;\ -2\mapsto U,\ 2\mapsto V&m&2^{-1}W_{m+1}^2\\
&&&U;\ -2\mapsto V,\ 2\mapsto U&m+1&-2^{-1}W_{m+1}^2
\end{array}
\]
For instance, in the row $(0,\{-2,2\})$ with $\tau(-2)=U$ we have
$\beta=0$, $n_U=1$ and $\chi=0$. Then~\eqref{eq:sign} adds
$(\psi-1)n_U+(\phi+n_U)=2m-2$ to the base $m-1$, which gives $m-1$ modulo
$2$. Here $L_U=L_V=(2)$, and the weight is the $V$-labeled point $2$. In
the next row $\chi=1$ and the weight is $-2$. The other rows are computed
in the same way. The labelings not listed put $2$ twice into $L_U$ or
$L_V$. Summing the rows gives the six formulas, with $z^{-1}=\mp\frac12$
for $z=\mp2$.
\end{proof}

By Corollary~\ref{cor:H2m} we also have $H_{2m}=(-1)^m H_m^2$ and
$H_{2m+1}=(-1)^m X_{m+1}^2$. Adding and subtracting the formulas of
Proposition~\ref{prop:cheb} gives, for $m\ge1$,
\begin{equation}\label{eq:sumdiff}
\begin{aligned}
X_{2m}+Y_{2m}&=2(-1)^m Y_mH_m,&X_{2m}-Y_{2m}&=(-1)^m X_mW_{m+1},\\
X_{2m+1}+Y_{2m+1}&=2(-1)^m Y_{m+1}H_m,&X_{2m+1}-Y_{2m+1}&=(-1)^m X_{m+1}W_{m+1}.
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:parity}
The integers $H_n$, $X_n$ and $Y_n$ are odd for $n\ge1$, and $4$ divides
$W_n$ for $n\ge2$.
\end{lemma}

\begin{proof}
The oddness of $H_n$ is~\cite[Lemma~1.5]{KrismanLucas}. We give a proof of
all four statements. By~\eqref{eq:values}, $W_2=4$ and $W_3=-16$. For
$n\ge4$ the formulas for $W_{2m}$ and $W_{2m+1}$ show by induction that
$4$ divides $W_n$. Next, $H_1=X_1=Y_1=1$. Let $n\ge2$ and write $n=2m$ or
$n=2m+1$ with $m\ge1$. Since $4$ divides $W_{m+1}$,
Proposition~\ref{prop:cheb} gives $X_{2m}\equiv Y_{2m}\equiv Y_mH_m$ and
$X_{2m+1}\equiv Y_{2m+1}\equiv Y_{m+1}H_m$ modulo $2$. Also
$H_{2m}=\pm H_m^2$ and $H_{2m+1}=\pm X_{m+1}^2$. The indices of $H$, $X$
and $Y$ on the right are smaller than $n$ in each case, so the claim
follows by induction.
\end{proof}

\begin{proposition}\label{prop:system}
For every $n\ge1$ the following pairs of integers are coprime:
\begin{enumerate}
\item $(H_n,X_n)$ and $(X_n,Y_n)$;
\item $(H_n,X_{n+1})$, $(H_n,W_{n+1})$ and $(Y_n,W_{n+1})$;
\item $(Y_n,W_n)$, if $n\ge2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Each pair has an odd entry by Lemma~\ref{lem:parity}. So it suffices to
show that no odd prime divides both entries. For $n\le3$ this is read off
from~\eqref{eq:values}. Let $n\ge4$ and write $n=2m$ or $n=2m+1$. Then
$m\ge2$, and $m$ and $m+1$ are smaller than $n$. We assume the statement
at $m$ and at $m+1$. Let $p$ be an odd prime. By Corollary~\ref{cor:H2m}
and Proposition~\ref{prop:cheb},
\begin{gather*}
p\mid H_{2m}\iff p\mid H_m,\qquad p\mid H_{2m+1}\iff p\mid X_{m+1},\\
p\mid W_{2m}\iff p\mid Y_m,\qquad p\mid W_{2m+1}\iff p\mid W_{m+1}.
\end{gather*}
Suppose that $p$ divides both entries of one of the pairs at $n$. We use
Proposition~\ref{prop:cheb} and~\eqref{eq:sumdiff}, and reach in each
case a pair at $m$ or at $m+1$ whose entries are both divisible by $p$.
This contradicts the assumption.

\emph{The case $n=2m$.} If $p$ divides $H_{2m}$ and $X_{2m}$, then $p$
divides $H_m$ and $X_mW_{m+1}$. So $p$ divides both entries of $(H_m,X_m)$
or of $(H_m,W_{m+1})$. If $p$ divides $X_{2m}$ and $Y_{2m}$, then $p$
divides $Y_mH_m$ and $X_mW_{m+1}$. So $p$ divides both entries of one of
$(X_m,Y_m)$, $(Y_m,W_{m+1})$, $(H_m,X_m)$, $(H_m,W_{m+1})$. If $p$ divides
$Y_{2m}$ and $W_{2m}$, then $p$ divides $Y_m$ and $X_mW_{m+1}$. The pair is
$(X_m,Y_m)$ or $(Y_m,W_{m+1})$. If $p$ divides $H_{2m}$ and $X_{2m+1}$,
then $p$ divides $H_m$ and $X_{m+1}W_{m+1}$. The pair is $(H_m,X_{m+1})$ or
$(H_m,W_{m+1})$. If $p$ divides $H_{2m}$ and $W_{2m+1}$, then $p$ divides
$H_m$ and $W_{m+1}$. The pair is $(H_m,W_{m+1})$. If $p$ divides $Y_{2m}$
and $W_{2m+1}$, then $p$ divides $W_{m+1}$ and $Y_mH_m$. The pair is
$(Y_m,W_{m+1})$ or $(H_m,W_{m+1})$.

\emph{The case $n=2m+1$.} If $p$ divides $H_{2m+1}$ and $X_{2m+1}$, then
$p$ divides $X_{m+1}$ and $Y_{m+1}H_m$. The pair is $(X_{m+1},Y_{m+1})$ or
$(H_m,X_{m+1})$. If $p$ divides $X_{2m+1}$ and $Y_{2m+1}$, then $p$
divides $Y_{m+1}H_m$ and $X_{m+1}W_{m+1}$. The pair is one of
$(X_{m+1},Y_{m+1})$, $(Y_{m+1},W_{m+1})$, $(H_m,X_{m+1})$,
$(H_m,W_{m+1})$. If $p$ divides $Y_{2m+1}$ and $W_{2m+1}$, then $p$
divides $W_{m+1}$ and $Y_{m+1}H_m$. The pair is $(Y_{m+1},W_{m+1})$ or
$(H_m,W_{m+1})$. The remaining pairs involve the order $2m+2=2(m+1)$, to
which the formulas apply with $m+1$ in place of $m$. If $p$ divides
$H_{2m+1}$ and $X_{2m+2}$, then $p$ divides $X_{m+1}$ and
$Y_{m+1}H_{m+1}$. The pair is $(X_{m+1},Y_{m+1})$ or $(H_{m+1},X_{m+1})$.
If $p$ divides $H_{2m+1}$ and $W_{2m+2}$, then $p$ divides $X_{m+1}$ and
$Y_{m+1}$. The pair is $(X_{m+1},Y_{m+1})$. If $p$ divides $Y_{2m+1}$ and
$W_{2m+2}$, then $p$ divides $Y_{m+1}$ and $X_{m+1}W_{m+1}$. The pair is
$(X_{m+1},Y_{m+1})$ or $(Y_{m+1},W_{m+1})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plus}]
We have $H_0=H_1=1$. Let $m\ge1$. By Corollary~\ref{cor:H2m},
$H_{2m}=\pm H_m^2$, $H_{2m+1}=\pm X_{m+1}^2$ and $H_{2m+2}=\pm H_{m+1}^2$.
By Proposition~\ref{prop:system} the pairs $(H_m,X_{m+1})$ and
$(H_{m+1},X_{m+1})$ are coprime. So $H_{2m}$ and $H_{2m+1}$ are coprime,
and so are $H_{2m+1}$ and $H_{2m+2}$. Also $H_1$ and $H_2$ are coprime.
This covers every $e\ge0$. The Hankel determinants of the reduction of
$G_{x^2-2}$ modulo a prime $p$ are the reductions of the integers
$H_e(x^2-2)$, so no two consecutive ones vanish.
\end{proof}

\begin{remark}
The argument uses the map $x^2-2$ through the finite critical orbit and
through $T(-2)=T(2)$. The second fact removes all but two labelings in
each case, so that $W_{2m}$ and $W_{2m+1}$ are single products. For
$x^2+1$ and $x^2-1$ consecutive Hankel determinants over $\Z$ are not
always coprime. By Proposition~\ref{prop:F2} below, those of orders $11$
and $12$ are both even.
\end{remark}

\subsection{The prime \texorpdfstring{$2$}{2}}
Modulo $2$ the maps $x^2+1$ and $x^2-1$ coincide, so $G_{x^2+1}$ and
$G_{x^2-1}$ have the same reduction $\tilde G\in\F_2((x^{-1}))$. Here
$Z=\{1,0\}$, since $T(1)=0$ and $T(0)=1$. The doubling identity shows that
$\tilde G$ is not badly approximable. This is why no reduction modulo $2$
can give Theorem~\ref{thm:two} for $x^2\pm1$. Krisman had observed this
numerically~\cite[Section~8.1]{KrismanOrbits}.

\begin{proposition}\label{prop:F2}
For every $k\ge0$, $H_e(\tilde G)=0$ for $11\cdot2^k\le e\le12\cdot2^k+1$.
Hence $\tilde G$ is not badly approximable over $\F_2$.
\end{proposition}

\begin{proof}
Let $\kk$ and $c$ be arbitrary, and suppose $D(e,\Sigma)=0$ for all
$\Sigma\subseteq Z$ with $|\Sigma|\le e$ and all $e$ with $\underline e\le e\le \overline e$, where
$\underline e\ge2$ and $Z$ has at most two points. Let $2\underline e\le N\le2\overline e-1$ and
$N=2m+\eps$. Then $\underline e\le m$ and $m+\eps\le \overline e$, and $N-|\Sigma|\ge1$. Every
term of~\eqref{eq:doubling} contains the factor $D(m+\eps,\Sigma_U)$, which
vanishes. So $D(N,\Sigma)=0$ for $2\underline e\le N\le2\overline e-1$. Over $\F_2$ with $c=1$, a
direct computation of the twelve determinants of orders $11$, $12$ and $13$
shows that $D(e,\Sigma)=0$ for $11\le e\le13$ and all $\Sigma\subseteq\{0,1\}$. It
is done in \texttt{check\_chebyshev.py}. Induction on $k$ gives the
intervals $[11\cdot2^k,12\cdot2^k+1]$, of length $2^k+2$. By
Lemma~\ref{lem:cf}(3), at most $\ell-1$ consecutive Hankel determinants
vanish when all partial quotients have degree at most $\ell$.
\end{proof}

\section{Proofs of the main theorems}\label{sec:proofs}

We now collect the results of Sections~\ref{sec:hankel} to~\ref{sec:plus}
into proofs of the theorems stated in the introduction.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(1) is Proposition~\ref{prop:rational}. For every other $T$ the series
$G_T$ is not rational. Then Theorem~\ref{thm:transfer} gives
$\mu(S_T(a))=1+\rho(T)$, and Corollary~\ref{cor:rhorational} shows that
$\rho(T)$ is rational. This is part~(2). The six values in part~(3) are
$1+\rho(T)$ with $\rho(T)$ from Theorems~\ref{thm:three}
and~\ref{thm:four}. For every other $T$, Theorem~\ref{thm:4725} gives
$\rho(T)\le47/25$, so $\mu(S_T(a))\le72/25$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orbit}]
Part~(1) is Proposition~\ref{prop:orbit}. Part~(2) follows from
Theorems~\ref{thm:inf} and~\ref{thm:transfer}, since $1+6143/4609=10752/4609$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
In each case we show that no two consecutive Hankel determinants vanish.
Then $G_T$ is not rational, all gaps have length at most $2$ by
Lemma~\ref{lem:cf}(3), and $\rho(T)=1$ by Proposition~\ref{prop:terminal}(3).
Theorem~\ref{thm:transfer} gives $\mu(S_T(a))=2$.

(1) This is Theorem~\ref{thm:fixed}.

(2) For $b\ge2$ this is Theorem~\ref{thm:F2}, and for $b=0$ it is
Theorem~\ref{thm:minus}.

(3) Let a prime $p$ divide $b$ and $c$. By Lemma~\ref{lem:coef} the
coefficients of $G_T$ are polynomials in $b$ and $c$ with integer
coefficients. So the reduction of $G_T$ modulo $p$ is the series
$\sum_nx^{-2^n}$ of the map $x^2$ over $\F_p$. By Theorem~\ref{thm:fixed}
with $b=0$ over $\F_p$, all Hankel determinants of this series are
non-zero. So no $H_e(T)$ is divisible by $p$. This is Krisman's
theorem~\cite[Theorem~1.2]{KrismanOrbits}, whose proof uses folding
instead. If $c=-b$, then $b=0$ gives $x^2$, and $|b|\ge2$ gives a prime
dividing $b$ and $c$. The remaining members $b=\pm1$ are $x^2+x-1$ and
$x^2-x+1$.

(4) Let an odd prime $p$ divide $b$ and $c+2$. As in~(3), the reduction of
$G_T$ modulo $p$ is the reduction of $G_{x^2-2}$. By
Theorem~\ref{thm:plus}, no two consecutive $H_e(T)$ are divisible by $p$.
For $x^2+1$ take $p=3$, and for $x^2-2$ any odd prime.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:allc}]
For $c=0$ and for $|c|\ge2$ some prime divides $b=0$ and $c$, and
Theorem~\ref{thm:two}(3) applies. For $c=1$ apply Theorem~\ref{thm:two}(4)
with $p=3$, and for $c=-1$ apply Theorem~\ref{thm:two}(2) with $b=0$.
\end{proof}

For $x^2+1$ more is true. The proof of Theorem~\ref{thm:two}(4) shows
that $G_{x^2+1}$ is badly approximable over $\Q$ and modulo $3$, with
partial quotients of degree at most $2$. The degree $2$ occurs in both
cases, since $H_3(x^2+1)=0$.

\section{The open cases}\label{sec:open}

By Theorems~\ref{thm:main}, \ref{thm:orbit} and~\ref{thm:two},
Conjecture~\ref{conj:two} remains open for the families $(x-1)(x+b+1)$
with $b=-3$ or $b\le-5$ and $x^2+bx-1$ with $|b|\ge2$, and for the maps
with infinite orbit of $0$ not covered by Theorem~\ref{thm:two}. In the two
families the conjecture is equivalent to the non-vanishing of all Hankel
determinants. The reason is that the orbit of $0$ is periodic or enters a
cycle, so a pole once created returns to $c$.

\begin{theorem}\label{thm:equiv}
Let $T=(x-1)(x+b+1)$ or $T=x^2+bx-1$, with $b\ne0$, and suppose $T$ is not
one of the seven maps of Theorem~\ref{thm:main}. Then $\rho(T)=1$ if and
only if $H_e(T)\ne0$ for every $e$.
\end{theorem}

\begin{proof}
If no $H_e(T)$ vanishes, all gaps are $1$ and $\rho(T)=1$. Conversely,
suppose some $H_e(T)$ vanishes, so that some gap has length at least $2$.
If some gap has length at least $3$, then $\rho(T)>1$ by
Lemma~\ref{lem:chain}(4). So assume all gaps have length at most $2$.
A convergent with gap $2$ has a lift with gap
$2+2\delta\ge2$, by Proposition~\ref{prop:lift}(4). So its lift sequence is
infinite, and it contains a gap of length at least $4$ as soon as one of
its members has a pole at $c$. We show that this happens.

Let $T=(x-1)(x+b+1)$. Then $c=-(b+1)\ne0$, $T(c)=0$ and $T(0)=c$. Let $R$
be a convergent with gap $2$. If $R$ is regular at $c$, then $\lift R$ has
a simple pole at $0$ with residue $1$, by Proposition~\ref{prop:lift}(3).
Since $T(c)=0$, the second lift has a pole at $c$, by
Proposition~\ref{prop:lift}(2).

Let $T=x^2+bx-1$. Then $c=-1$, $T(c)=-b$ and $T(-b)=c$, and $0$ is not on
the cycle $\{c,-b\}$. Let $R$ be the convergent of least degree with gap
$2$, and write $R=\lift{\widetilde R}$ as in Proposition~\ref{prop:descent}. If
$\delta(\widetilde R)=0$, then $\widetilde R$ is a convergent of smaller degree $m$ with
$L(\widetilde R)=2m+2$, that is, with gap $2$. This contradicts the choice of $R$. So
$\widetilde R$ has a pole at $c$. Since $T(-b)=c$ and $-b\ne0$, the function $R$ has a
pole at $-b$, and since $T(c)=-b$, the function $\lift R$ has a pole at
$c$.
\end{proof}

The proof of Theorem~\ref{thm:F2} would give the conjecture for the first
family if its inequalities could be extended to negative $b$. They cannot
be extended directly, since $\Delta'^{\rm o}\le\Delta'^{\rm e}$ fails for
$b<0$. For the second family the kernel recursion of
Lemma~\ref{lem:kernel} closes on the two points of the cycle $\{c,-b\}$ in
the same way. There the conjecture amounts to the non-vanishing of the
resulting rational quantities.

When the orbit of $0$ is infinite, the situation is different. Hankel
determinants do vanish, and the conjecture concerns the lengths of the
zero runs.

\begin{proposition}\label{prop:c1}
Let $T=x^2+bx+1$ with $b\notin\{-1,-2\}$. Then $H_e(T)=0$ for every
$e=3\cdot2^j$, $j\ge0$. The corresponding lift sequence of convergents has degrees
$3\cdot2^j-1$ and gaps $2$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:orbit} the orbit of $0$ is infinite. The
convergent $1/(x-1)$ has gap $1$, because $H_2=-b-1\ne0$. It has a simple
pole at $c=1$ with residue $1\ne-b$, so its first defect is $1$. Its only
pole is $z_1=1$, so by Proposition~\ref{prop:defects}(1) all later defects
vanish. By~\eqref{eq:chainrec} the lift sequence has degrees $1$, then
$3\cdot2^j-1$ for $j\ge0$, and from degree $2$ on the gaps are $2$. So
$3\cdot2^j$ is never a convergent degree.
\end{proof}

For $x^2+1$ these are the zeros of Corollary~\ref{cor:H2m}. For $x^2+x+1$
they are the only zeros with $e\le383$. Such lift sequences have limit ratio $1$
and do not contradict Conjecture~\ref{conj:two}.

\subsection*{Numerical evidence}
All the following computations are exact, but they are not proofs. A
Hankel determinant that is non-zero modulo a prime is non-zero over $\Q$.
So gaps computed modulo a prime are upper bounds for the gaps over $\Q$.
\begin{enumerate}
\item Consider the families $(x-1)(x+b+1)$ and $x^2+bx-1$, without the
seven special maps. For every member with $|b|\le1000$ one of the primes
$1000003$, $1000033$, $1000037$ has the following property. All Hankel
determinants of order at most $8192$ are non-zero modulo that prime. For $|b|\le100$ the same holds up to
order $65536$.
\item For the $841$ maps with infinite orbit of $0$ and $|b|,|c|\le15$, the
convergent degrees were computed up to order $1000$ modulo two primes,
with identical results. The largest relative gap $(d'-d)/d$ with
$300\le d<d'\le500$ is $0.0052$. It occurs at $d=383$ for every map with
$c=1$. This gap lies on the lift sequence of Proposition~\ref{prop:c1}.
\item For $10114$ maps outside the seven special ones, among them all maps
with $|b|,|c|\le12$, no gap of length at least $3$ occurs up to order
$700$.
\end{enumerate}

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5 and Claude
Fable 5.2 from Anthropic in Claude Code, and GPT-6.2 Sol and GPT-6.3 Astra
from OpenAI in Codex.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}